%% file: main.tex
\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,left=27mm,right=27mm,top=25mm,bottom=27mm]{geometry}
\usepackage{amsmath,amssymb,mathtools,mathrsfs}
\usepackage[expansion=false]{microtype}
\usepackage{booktabs,array,longtable,enumitem}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Constant Trace, Finite Isogeny Support, and Complete Models of Fourfold Intersection Forms},pdfauthor={Chunqing Liu and Chuyu Liu},pdfsubject={Actual numerical intersection forms in positive characteristic; CC BY 4.0},pdfkeywords={Hodge standard conjecture, constant trace, numerical equivalence, primitive intersection form, Honda--Tate theory, algebraic correspondence, positive characteristic}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{maintheorem}{Theorem}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}

\newcommand{\F}{\mathbb F}
\newcommand{\PP}{\mathbb P}

\newcommand{\CH}{\operatorname{CH}}

\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Hom}{Hom}

\DeclareMathOperator{\Bl}{Bl}
\allowdisplaybreaks[2]
\setlist[enumerate,1]{label=\textup{(\roman*)},leftmargin=2.1em}
\setlist[itemize]{leftmargin=1.6em}
\title[Constant trace and fourfold intersection forms]{Constant trace, finite isogeny support,\texorpdfstring{\\}{ }and complete models of fourfold intersection forms}
\author{Chunqing Liu}
\author{Chuyu Liu}
\date{4 January 2027}
\thanks{\copyright\ 2027 Chunqing Liu and Chuyu Liu. Licensed under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.}
\begin{document}
\begin{abstract}
Let $B$ be a smooth projective threefold over an algebraically closed
field $k_0$ of positive characteristic. We associate to $B$ a nonnegative
additive isogeny invariant $\delta_B$ of abelian varieties and prove that
the primitive negative index of $C\times B_k$ equals
$\delta_B(\operatorname{Tr}_{k/k_0}J(C))$ for every algebraically closed
extension and every smooth projective curve $C$. When
$k_0=\overline{\mathbb F}_p$, at most $b_3(B)-b_1(B)$ geometric simple
isogeny types support this invariant. The entire residual numerical
block vanishes off this stable spectral support. Uniform boundedness
over all curves is equivalent to vanishing, and can be tested on one
curve. We construct dense empty-support complete intersections and
blowups with prescribed nonempty support but positive complete forms.
For selected fourfold sections of powers, actual correspondences split
off a positive four-factor block and bound the remaining space
cubically. We then recover the whole numerical middle space in two
families: curve--threefold models and arbitrary finite iterations with
abelian envelopes. Their positive forms, using explicitly stated
external abelian Hodge inputs, retain all divisor tests and admit
actual inverses. Finally, a degree-two cup-product obstruction
separates these families from complete-intersection-origin fourfolds
under smooth proper specialization. A numerically polarized fixed-generic
smooth comparison is rigid under a non-birationally-ruled hypothesis.
Products and ample cuts retain every original primitive packet with
an explicit positive scaling of its intersection form.
\end{abstract}
\maketitle
\input{sections/introduction}
\input{sections/trace}
\input{sections/finite-support}
\input{sections/spectral-exclusion}
\input{sections/prescribed-support}
\input{sections/ambient-refinement}
\input{sections/coefficient-laws}
\input{sections/power-sections}
\input{sections/tensor-remainders}
\input{sections/nonabelian-models}
\input{sections/iterated-models}
\input{sections/cup-obstruction}
\section*{Acknowledgments}
The authors used ChatGPT to assist with this research.

\input{references}
\end{document}

%% file: sections/introduction.tex
\section{Introduction}
\label{sec:introduction}

For a smooth projective fourfold, the numerical middle intersection
form is nondegenerate, but the sign of its primitive part is not
determined by the divisor index theorem. Its positivity is the
codimension-two numerical case of the Hodge standard conjecture
\cite{Grothendieck1969,moKleiman}. Two questions naturally
arise. For a varying curve times a fixed threefold, which part of the
curve can contribute a negative direction? After taking a
four-dimensional complete intersection in a power, which actual
middle cycles remain, and which form do they carry? We answer the
first question by a constant-trace invariant with finite geometric
isogeny support. For the second, we give complete numerical models
and actual correspondence inverses in two families. The common
object throughout is the specified numerical intersection form,
together with all of its divisor tests.

\subsection{Conventions and the primitive negative index}

All varieties are smooth, projective, and geometrically connected
unless stated otherwise. Ground fields have characteristic $p>0$.
We write
\[
 N^r(V)=\CH^r(V)_{\Q}/\mathord{\equiv}_{\rm num},\qquad
 \rho(V)=\dim_{\Q}N^1(V).
\]
Numerical duality is the perfect pairing between complementary
codimensions. An \emph{actual correspondence} is a rational algebraic
cycle acting by pullback, intersection, and pushforward. Its asserted
identities will be specified as Chow, cohomological, or numerical
identities. Cohomological assertions concern actual cycles, without
presuming a cycle-class map out of $N^2(V)$.
We use $H^j(V)=H^j_{\mathrm{et}}(V,\Q_\ell)$, with $\ell\ne p$;
Tate twists are displayed when Frobenius weights are relevant.

On a fourfold $X$, put $Q_X(z,w)=\deg_X(zw)$. For an ample rational
divisor $L$, define
\[
 P_L^2(X)=\ker\bigl(L:N^2(X)\longrightarrow N^3(X)\bigr)
          =(LN^1(X))^\perp,\qquad
 \nu(X)=n_-(Q_X|P_L^2(X)_{\R}).
\]
The divisor index theorem gives
\begin{equation}\label{eq:inertia-background}
 N^2(X)_{\R}=LN^1(X)_{\R}\perp P_L^2(X)_{\R},\qquad
 \nu(X)=n_-(Q_X)-\rho(X)+1.
\end{equation}
In particular $\nu(X)$ is independent of $L$, and $\nu(X)=0$
means strict positivity on every nonzero numerical primitive class.
This background identity and its birational and generically finite
applications were treated in \cite{LiuLiuInertia}. The present
paper concerns the finer mixed forms and complete models described
below.

\subsection{Constant trace and a finite table of coefficients}

Fix a threefold $B/k_0$, where $k_0$ is algebraically closed. For
$k/k_0$ algebraically closed and a curve $C/k$, let
$T_C=\operatorname{Tr}_{k/k_0}J(C)$ be the trace over the entire
extension. The curve projectors split the middle numerical form
on $C\times B_k$ into an outer hyperbolic block and a mixed block.
The latter splits further as a negative divisor block and a
nondegenerate residual space $\mathcal E_{C,B,h}$, where $h$ is an
ample class on $B$. Its negative index is exactly $\nu(C\times B_k)$.

\begin{maintheorem}[Trace formula and finite support]
\label{intro:trace}
There is a nonnegative integer-valued invariant $\delta_B(A)$ of
abelian varieties over $k_0$, additive under products and invariant
under isogeny, such that
\begin{equation}\label{eq:intro-trace}
 \nu(C\times B_k)=\delta_B(T_C),\qquad
 0\le\delta_B(A)\le2\dim(A)\bigl(b_3(B)-b_1(B)\bigr).
\end{equation}
If $k_0=\overline{\F}_p$, there is an intrinsic finite set
$\mathscr S_B$ of geometric simple abelian isogeny types, with
$|\mathscr S_B|\le b_3(B)-b_1(B)$, for which
\begin{equation}\label{eq:intro-finite}
 \nu(C\times B_k)=
 \sum_{S\in\mathscr S_B}m_S(T_C)\,\delta_B(S).
\end{equation}
Off $\mathscr S_B$, the entire corresponding residual numerical
block is zero. The following are equivalent: a uniform bound on
$\nu(C\times B_k)$ over all such curves and extensions; vanishing
of every coefficient $\delta_B(S)$; and $\nu(D_B\times B)=0$ for
one suitable actual curve $D_B/k_0$ whose Jacobian contains all
types in $\mathscr S_B$.
\end{maintheorem}

Theorems~\ref{tr:localization}, \ref{tr:exact-invariant},
\ref{tr:finite-formula}, and \ref{tr:single-test} prove the statement.
The underlying trace identification is an isometry of real
numerical forms. Its construction normalizes an isogeny by a real
polynomial in a positive Rosati operator. No rational isometry is
asserted. The finite set is obtained from integral Frobenius roots
on primitive $H^3(B)(1)$, allowing collisions after \emph{every}
finite extension. Thus root-of-unity ratios are retained.

The theorem reduces a family of negative indices to a finite table;
it does not prove that the table vanishes. In particular, uniform
boundedness is an equivalent condition to be established, rather
than an estimate already supplied by finite support. We also give
explicit trace-zero curves in every genus and every characteristic
(Proposition~\ref{tr:trace-zero-curves}).

\subsection{Geometric control of support and sign}

The finite set records which isogeny types can support an actual
residual class. Its occurrence alone does not determine the sign
of that class. The following pair of constructions makes the
distinction precise.

\begin{maintheorem}[Empty and prescribed support]
\label{intro:support}
In the parameter space of smooth three-dimensional complete
intersections of multidegree $(d_1,\ldots,d_r)$ in $\PP^{r+3}$,
with $\sum_i d_i\ge r+4$, there is a Zariski-dense set of closed
points over finite fields for which the geometric threefold $B$
has empty stable integral support. For every curve over every
algebraically closed extension,
\[
 N^2(C\times B_k)=\Q h_B^2\oplus\Q t h_B,
 \qquad P^2(C\times B_k)=0,
\]
and numerical and $\ell$-adic homological equivalence agree in
codimension two for every $\ell\ne p$.

Given such a $B$ and any finite list of simple abelian types with
prescribed positive multiplicities, a smooth curve $D'\subset B$
can be chosen so that $J(D')$ contains the prescribed product
$\prod_iS_i^{m_i}$ as an isogeny factor. For
$\widetilde B=\Bl_{D'}B$, the candidate support is exactly the
geometric simple support of $J(D')$, all coefficients
$\delta_{\widetilde B}(S)$ vanish, and
\[
 \dim P^2(C\times\widetilde B_k)
 =1+\dim_{\Q}\Hom(J(C),J(D')_k)_{\Q}.
\]
This complete primitive form is positive definite, with the same
codimension-two numerical--homological comparison for every
$\ell\ne p$.
\end{maintheorem}

These are Theorems~\ref{sp:thm:dense} and
\ref{sp:thm:prescribed}. The second construction may introduce
additional isogeny types, which are explicitly included in its
support. Its sign follows from the negative of the divisor form
of the actual exceptional surface $C\times D'$. Neither part
requires the abelian Hodge theorem. Section~\ref{sp:sec:ambient}
also removes a positive ambient abelian sector by an actual
projector and an exact factorial comparison, leaving a smaller
finite support in vanishing $H^3$.

\subsection{Complete residuals on selected power sections}

For a polarized fourfold $(X,h)$, consider a smooth fourfold
$Y\subset X^n$ cut out by $d=4n-4$ divisors in $|b\sum_i h_i|$.
We require its factor projections to be finite and its Picard
group to be the restriction of that of $X^n$. The complete
external space $\mathcal E_n$ is generated by all pullbacks of
$N^2(X)$ and all products of divisors from distinct factors.
Let $\mathcal M_n$ denote the mixed divisor space. The residual
is defined in the \emph{entire} numerical middle space by
\[
 \mathcal R_n=(\mathcal E_n\oplus H\mathcal M_n)^\perp
                 \subset N^2(Y),\qquad H=\sum_i h_i|_Y.
\]
For $X/\overline{\F}_p$, $4\mid n$, and every sufficiently large
even $b$, we select such sections whose new vanishing cohomology
has no root-of-unity Frobenius eigenvalue after twist. Every
actual middle cycle class on these sections is consequently
ambient. This conclusion alone does not assert an algebraic
ambient preimage.

\begin{maintheorem}[Actual residual splitting]
\label{intro:residual}
For every admissible section,
\[
 \nu(Y)=n\nu(X)+n_-(\mathcal R_n).
\]
Under the external abelian Hodge input specified below, actual
correspondences split off a positive block $U_4$ supported on
four degree-one factors:
\[
 \mathcal R_n=U_4\perp\mathcal R'_n.
\]
For selected sections, writing $\beta_j=b_j(X)$,
$\rho=\rho(X)$, $s_X=\dim N^2(X)$, and
$m_n=\rho(Y)-n\rho$, one has
\begin{align*}
 \dim\mathcal R'_n\le{}&
 n\beta_4+n(n-1)\beta_3\beta_1+\binom n2\beta_2^2
       +3\binom n3\beta_2\beta_1^2\\
 &{}-ns_X-\binom n2\rho^2-m_n.
\end{align*}
For selected sections, if $H^1(X)=0$ and $H^2(X)(1)$ is spanned by divisor classes,
then $\mathcal R_n=0$ and $\nu(Y)=n\nu(X)$, without any abelian
Hodge input or an assumption that $H^4(X)$ is algebraic.
\end{maintheorem}

The detailed statements are Proposition~\ref{mo:external} and
Theorems~\ref{mo:selector}, \ref{mo:quartic-projector},
\ref{mo:cubic-bound}, and \ref{mo:zero-residual}. The dimension
bound is cubic in $n$. Neither it nor the exact zero-residual
case bounds the total negative index sublinearly in $n$.

\subsection{Two complete numerical models}

The next statements supply actual inverses where the selector
by itself supplies only ambient cohomology.

\begin{maintheorem}[Complete models and finite iteration]
\label{intro:models}
Let $B$ be an empty-support complete intersection as in
Theorem~\ref{intro:support}, let $C/\overline{\F}_p$ be a curve,
and put $X=C\times B$. For selected $Y\subset X^n$ there are
actual rational correspondences giving
\[
 N^2\bigl(C^n\times(\PP^3)^n\bigr)
       \xrightarrow{\sim}N^2(X^n)\xrightarrow{\sim}N^2(Y).
\]
They identify all divisor tests and multiply the specified middle
form by $b^{4n-4}(\deg_B h_B^3)^n$.

Starting instead with a polarized abelian fourfold $A_0$, any
finite sequence of selected power-section operations produces
a fourfold $X_a$ embedded in $A_a=A_0^{m_a}$, $m_a=\prod_{s=1}^a n_s$,
with actual fundamental class $\Omega_a$ a specified product of
coordinate nef divisors. Actual rational correspondences give
\[
 N^2(A_a)\xrightarrow{\sim}N^2(X_a),\qquad
 Q_{X_a}(j_a^*u,j_a^*v)=\deg_{A_a}(uv\Omega_a),
\]
and identify the complete primitive space with
$\ker(\Omega_a L_a:N^2(A_a)\to N^{\dim A_a-1}(A_a))$.

Using $\mathrm{AVH}$, all these fourfolds have $\nu=0$.
Using $\mathrm{AVD}_\ell$ as well, the first family satisfies
$D^2_\ell$, and each fourfold in the second satisfies $D_\ell$
in every codimension. Every positive-depth member of the second
family has ample canonical class and contains no rational curve.
\end{maintheorem}

Theorems~\ref{mo:complete-model}, \ref{mo:nef-transfer}, and
\ref{mo:tower} give the precise polarizations, inverses, and
quantifiers. For the curve model, genus zero uses only Tate
blocks; genus one uses Ancona's numerical Hodge theorem for
abelian fourfolds. In every positive genus an explicit class
in the complete residual is nonzero and has positive square
(Proposition~\ref{mo:nonzero-residual}). For the second family,
the mixed nef product is retained at every depth. Positivity
at its boundary follows by correcting primitive vectors for
nearby ample forms and using the nondegeneracy of the specified
intersection operator.

These families are not universal smooth-specialization models.
Section~\ref{sec:cup-obstruction} proves that injectivity of
$\Sym^2H^2\to H^4$, together with $H^1=0$, persists through
all finite power-section iterations from a projective-space
complete-intersection fourfold. Curve-product-origin models
retain a nonzero square-zero divisor class, and abelian-origin
models have nonzero $H^1$. Smooth proper base change therefore
separates the families, even along finite chains of traits. Section~\ref{sec:cup-obstruction} also gives a fixed-generic rigidity application of the Matsusaka--Mumford theorem, and exact retention of primitive packets under products with arbitrary positive-dimensional factors and specified ample cuts.

\subsection{External inputs and relation to earlier work}
\label{sec:external-inputs}

We use the names $\mathrm{AVH}$ and $\mathrm{AVD}_\ell$ for,
respectively, the Hodge standard theorem for numerical cycles
on abelian varieties in all dimensions and codimensions, and
the equality of numerical and rational $\ell$-adic homological
equivalence on abelian varieties. Their roles are separate.
The trace formula, finite table, empty-support construction,
prescribed-support blowups, and basic coefficient laws do not require
either input. The ambient positive sector and four-factor
positive block use the codimension-two part of $\mathrm{AVH}$.
The coordinate-nef argument uses $\mathrm{AVH}$ on the full
numerical algebra. Statements invoking $\mathrm{AVD}_\ell$
are marked individually.

Both assertions are stated explicitly in Corollary~8.4 of the
OpenAI manuscript \cite{moOpenAICM} as consequences of its
Theorem~1.1 on CM abelian varieties and the implication from
CM Hodge to abelian standard conjectures due to Milne
\cite[Theorem 3.3(a),(b)]{moMilnePolarizations}.
Van Hoften and Sempliner give a presentation
\cite[Theorem I and \S1.1.2]{moVanHoftenSempliner};
Milne's report of 2 January 2027 states the resulting abelian
Hodge theorem \cite[Theorem 3.6]{moMilne2027}.
The assertions concern abelian varieties, not arbitrary
nonabelian fourfolds. They are used as external inputs in
the statements specified above. Ancona's theorem \cite[Theorems 1.3--1.4]{moAncona}
supplies the smaller numerical input for the genus-one model.
Its comparison theorem for infinitely many $\ell$ is not
substituted for an every-$\ell$ conclusion.

Several structural ingredients have direct classical
predecessors. Chow trace and Lang--N\'eron are used in the form
proved by Conrad \cite{ConradTrace}. Picard--Albanese
correspondences and real Rosati positivity are classical
\cite{SchollMotives,MilneAV}. Achter, Casalaina-Martin, and
Vial discuss effective weight-one realization over finite
fields, the actual primitive projector $L\Lambda L$, and
Chow-trace descent \cite[\S1.4, Lemma 2.6, \S3.3.1]{ACMVDescending};
see also \cite[Proposition 1.7]{MilneRamachandran}.
We use these as inputs. The intersection-form statement here
is the exact additive numerical invariant, its stable finite
support, whole-block vanishing, and its testing equivalences.

The selectors use classical nonspecialness, monodromy, and
Chebotarev, with the parity and finite-extension conditions
written out \cite{KatzNiveau,KatzPandharipande,moDeJongKatz}.
The positive mixed relation is an application of Cattani's
abstract theorem \cite{moCattani}; the specified real
coordinate cone and the strict boundary passage are verified
in Section~\ref{mo:sec-towers}. Stability of the Lefschetz
standard conjecture under products and hyperplane sections,
and finite-field algebraic K\"unneth projectors, are classical
\cite[Proposition 4-3]{moKleiman}. The rational polynomial construction of inverse correspondences is classical as well \cite[Lemma 2.7]{Kleiman1968}. The compatible inverse
operators and complete numerical recovery, rather than these
stability facts alone, are used in the model construction.

Chen \cite[Corollary 9.1]{Chen2027} states numerical positivity
and numerical--$\ell$-adic homological equivalence for
codimension-two cycles on arbitrary smooth projective varieties
over algebraically closed fields of positive characteristic.
We record the scope of that assertion and do not use it as an
input. Its acceptance would force every coefficient $\delta_B(S)$
to vanish and would subsume the sign-only conclusions for the
families constructed here. The full numerical identifications,
specified pairing coefficients, actual correspondence inverses,
and geometric support constructions are additional data, and
are the emphasis of the present results. 

The prime-field normal form and free-involution construction
of \cite{LiuLiuPrimeField} concern an anti-invariant space and
an exact amplification factor $n/2$. The ordinary sections
here have a different decomposition, with factor $n$ and the
full residual $\mathcal R_n$; the two formulas concern different
quadratic spaces. The prescribed surface-fibration pairing in
\cite{LiuLiuSurfacePairing} describes a different coefficient
system and a Chow remainder, whereas the trace formula here
is an equality on numerical spaces of products. The symplectic
cycle realization and prescribed pairing on a common surface
in \cite{LiuLiuSymplectic} retain specified classes and their
intersection numbers; the models of Theorem~\ref{intro:models}
identify the whole numerical middle space and all divisor tests.
In another direction, the Frobenius-volume approach in
\cite[Section~8.6, Eq.~(8.14)]{LiuLiuFrobenius} recovers the
self-intersection of a prescribed primitive fourfold class
through an exact difference of surface volumes. The present paper
instead describes entire numerical intersection forms through
constant trace, finite isogeny support, and algebraic correspondences.
None of these constructions gives the sign of every primitive
class on an arbitrary fourfold, nor constructs a negative
primitive class there.

%% file: sections/trace.tex
\section{Mixed numerical forms and the full constant trace}
\label{tr:section-trace}

Throughout this section $k_0\subset k$ are algebraically closed fields of
characteristic $p>0$, $B/k_0$ is a smooth projective connected threefold,
and $C/k$ is a smooth projective connected curve. Chow groups and numerical
groups have rational coefficients. Write $X=C\times B_k$, choose $o\in C(k)$,
and let $p_B:X\to B_k$ and $i_o:B_k\to X$ be the projection and the section.
Put $t=[\{o\}\times B_k]$. For an ample rational divisor $h$ on $B$, use
the same letter for its pullback and put $H=t+h$.

For $j=1,2$, the mixed numerical space is
\begin{equation}\label{tr:mixed-definition}
 M^j(C,B_k)=\ker i_o^*\cap\ker(p_B)_*\subset N^j(X).
\end{equation}
Its definition is accompanied by actual Chow operators
\begin{equation}\label{tr:curve-projectors}
 \Pi_0=p_B^*i_o^*,\qquad
 \Pi_2=t\,p_B^*(p_B)_*,\qquad
 \Pi_1=1-\Pi_0-\Pi_2.
\end{equation}
These are the three projectors of the pointed curve, acting on its factor
in $X$. In particular, a mixed numerical class always has an actual Chow
representative $Z$ satisfying $\Pi_1Z=Z$.

\begin{proposition}[The mixed intersection form]\label{tr:mixed-form}
The intersection form $Q_X(z,w)=\deg_X(zw)$ gives nondegenerate
orthogonal decompositions
\begin{align}
 N^2(X)&=\bigl(p_B^*N^2(B_k)\oplus t\,p_B^*N^1(B_k)\bigr)
                 \perp M^2(C,B_k),\label{tr:outer-mixed}\\
 M^2(C,B_k)&=hM^1(C,B_k)\perp\mathcal E_{C,B,h},
 \qquad \mathcal E_{C,B,h}=(hM^1)^\perp\cap M^2.
 \label{tr:residual-decomposition}
\end{align}
The first block in \eqref{tr:outer-mixed} is hyperbolic, and $hM^1$ is
negative definite. Moreover,
\begin{equation}\label{tr:primitive-decomposition}
 P_H^2(X)=(t-h)p_B^*P_h^1(B_k)\perp\mathcal E_{C,B,h},
 \quad
 P_h^1(B_k)=\{D:\deg_B(h^2D)=0\}.
\end{equation}
The first summand in \eqref{tr:primitive-decomposition} is positive
definite, with pairing $-2\deg_B(hDE)$. Consequently
\begin{equation}\label{tr:defect-residual}
 \nu(C\times B_k)=n_-(Q_X|\mathcal E_{C,B,h,\mathbb R}).
\end{equation}
\end{proposition}

\begin{proof}
The section and projection identities, together with $t^2=0$, show that
\eqref{tr:curve-projectors} consists of complementary idempotents. The
outer middle pairing is
\[
 Q_X(p_B^*u+t p_B^*D,p_B^*v+t p_B^*E)=\deg_B(uE+vD).
\]
The numerical pairing $N^2(B_k)\times N^1(B_k)\to\mathbb Q$ is perfect.
Thus the outer block is hyperbolic of inertia $(\rho(B_k),\rho(B_k))$;
its perpendicular is precisely $M^2$, which is nondegenerate.

If $D\in M^1$, then $tD=0$ numerically and $\deg_X(H^3D)=0$. The divisor
index theorem on $X$ therefore makes $\deg_X(h^2DE)$ negative definite
on $M^1$. Multiplication by $h$ is injective on $M^1$, and this proves
\eqref{tr:residual-decomposition}. On $B_k$, the divisor index theorem
also makes $h:N^1(B_k)\to N^2(B_k)$ an isomorphism. An outer class
$u+tD$ is killed by $H$ exactly when $u=-hD$ and $\deg_B(h^2D)=0$.
A mixed middle class is perpendicular to every outer $H$-multiple; its
remaining primitive equations are perpendicularity to $hM^1$. This
proves \eqref{tr:primitive-decomposition} and its stated sign.

For completeness, on any smooth projective fourfold $Y$, the divisor
index theorem and numerical duality give
\[
 N^2(Y)_{\mathbb R}=L N^1(Y)_{\mathbb R}\perp P_L^2(Y),\qquad
 \nu(Y)=n_-(Q_Y)-\rho(Y)+1
\]
for every ample $L$. The primitive form is nondegenerate and its negative
index is independent of $L$. Apply this identity to the decompositions
above to obtain \eqref{tr:defect-residual}.
\end{proof}

The cohomological primitive part needed below can be reached by an actual
divisor correspondence. Fix $\ell\ne p$ and put
\begin{equation}\label{tr:primitive-h3}
 V_{B,h,\ell}=\ker\bigl(h:H^3(B,\mathbb Q_\ell(1))
                        \longrightarrow H^5(B,\mathbb Q_\ell(2))\bigr),
 \qquad d_B=b_3(B)-b_1(B).
\end{equation}
Hard Lefschetz gives $\dim V_{B,h,\ell}=d_B$.

\begin{lemma}[Actual representatives in primitive cohomology]
\label{tr:actual-primitive}
If $z\in\mathcal E_{C,B,h}$ and $Z\in\operatorname{CH}^2(X)$ is any
representative with $\Pi_1Z=Z$, then
\begin{equation}\label{tr:actual-primitive-class}
 \operatorname{cl}_\ell(Z)\in
 H^1(C,\mathbb Q_\ell)\otimes V_{B,h,\ell}(1).
\end{equation}
\end{lemma}

\begin{proof}
The degree-one Lefschetz theorem supplies a symmetric rational divisor
correspondence $\Lambda_1\in\operatorname{CH}^1(B\times B)$ inducing the
inverse of $h^2:H^1(B)\to H^5(B)(2)$; see
\cite[\S4.3 and Theorem~4.4(ii)]{SchollMotives}. The associated operator
$P=L\Lambda_1L$ is the usual projector onto $hH^1(B)$ in $H^3(B)(1)$.
This construction also appears in
\cite[Lemma~2.6, proof of case (a)]{ACMVDescending}.

Apply the product of $\Lambda_1$ with the diagonal on $C$ to $hZ$, and
write the resulting actual divisor as
\[
 D_Z=(1_C\times\Lambda_1)_*(hZ),\qquad PZ=hD_Z.
\]
The divisor $D_Z$ is mixed because the operation acts on the $B$-factor.
On numerical mixed classes, $P$ is self-adjoint, has image in $hM^1$,
and fixes $hM^1$. The last assertion holds first on the cohomology of
actual mixed divisors and hence on their numerical classes. Thus $P$
is the orthogonal projector onto $hM^1$ and kills $z$. Injectivity of
$h:M^1\to M^2$ implies that $D_Z$ is numerically zero. Numerical and
rational $\ell$-adic homological equivalence agree for divisors, so
$\operatorname{cl}_\ell(D_Z)=0$. The cohomological kernel of $P$ on the
mixed summand is exactly the space in
\eqref{tr:actual-primitive-class}.
\end{proof}

We take the trace over the entire algebraically closed extension:
\[
 T_C=\operatorname{Tr}_{k/k_0}J(C),\qquad a_C=\dim T_C.
\]
By the trace theorem, its map $\tau:(T_C)_k\to J(C)$ has finite kernel;
the kernel may be infinitesimal
\cite[Theorems~6.2 and~6.4(4)]{ConradTrace}. Its image $A$ is therefore
isogenous to $(T_C)_k$, without necessarily descending as a subvariety.
Let $j:A\hookrightarrow J(C)$, and let $\lambda_J$ be the principal
polarization. In the isogeny category the endomorphism
\begin{equation}\label{tr:trace-projector}
 e=j(j^\vee\lambda_Jj)^{-1}j^\vee\lambda_J
\end{equation}
is a Rosati-self-adjoint idempotent. Curve--Jacobian correspondences
realize it as $e\in\pi_1\operatorname{CH}^1(C\times C)\pi_1$ with
$e^2=e={}^te$ \cite[Proposition~3.3 and Corollary~3.4]{SchollMotives}.
Poincare reducibility gives a complementary abelian variety $N$ with no
nonzero constant isogeny factor over $k/k_0$. Indeed, a homomorphism from
a constant abelian variety into $N\subset J(C)$ factors through $\tau$;
its image lies in the finite intersection of $N$ with $A$.

\begin{theorem}[Localization on the full constant trace]
\label{tr:localization}
For $j=1,2$ and every $Z\in\operatorname{CH}^j(C\times B_k)$,
\begin{equation}\label{tr:cycle-localization}
 \operatorname{cl}_\ell\bigl((\pi_1-e)\Pi_1Z\bigr)=0.
\end{equation}
In particular, $e$ is the identity on both $M^1(C,B_k)$ and $M^2(C,B_k)$.
If $m_C=\dim_{\mathbb Q}M^1(C,B_k)$, then
\begin{align}
 \dim M^2(C,B_k)&\le 2a_C b_3(B),\label{tr:mixed-bound}\\
 0\le\nu(C\times B_k)&\le\dim\mathcal E_{C,B,h}
 \le\min\{2a_Cb_3(B)-m_C,\ 2a_Cd_B\}.
 \label{tr:trace-bound}
\end{align}
If $T_C=0$, the entire numerical primitive form of $C\times B_k$ is
positive definite for every ample rational polarization.
\end{theorem}

\begin{proof}
Descend $C,o$, the abelian varieties, the projectors and the chosen cycle
to a finitely generated field $k_0\subset K\subset k$. The extension
$K/k_0$ is regular. The $K/k_0$-trace of $N_K$ vanishes, because any
nonzero trace would give a constant isogeny factor of $N$ after extension
to $k$. Lang--Neron makes $N_K(K)$ finitely generated
\cite[Theorem~7.1]{ConradTrace}. Its $\ell$-primary torsion is finite;
hence the inverse limit under multiplication by $\ell$ is zero and
\[
 T_\ell(N_K)^{G_K}=0,
 \qquad V_\ell(N_K)^{G_K}=0.
\]
The second assertion follows from the first by multiplying an invariant
rational vector by a power of $\ell$. Apply the same argument to the
dual abelian variety, or use a polarization and the triviality of the
cyclotomic character over $K\supset k_0$, to obtain
$H^1(N_{\overline K},\mathbb Q_\ell)^{G_K}=0$.

The cohomology of $B$ and all Tate twists are constant under $G_K$.
The class on the left of \eqref{tr:cycle-localization} is an invariant
in the tensor product of the trace-zero weight-one summand with
$H^{2j-1}(B)(j)$. It is therefore zero. A homologically zero actual cycle
is numerically zero, which proves the assertion about $e$.
This argument applies after every enlargement of $K$ needed to define
a cycle: the complement was chosen using the trace over all of $k$.

Choose actual mixed representatives of a rational basis of $M^2$ and
apply $e$. Their classes lie in
$eH^1(C)\otimes H^3(B)(2)$, a space of dimension $2a_Cb_3(B)$.
The numerical Gram matrix of this basis is invertible, by
Proposition~\ref{tr:mixed-form}. Pairing any proposed
$\mathbb Q_\ell$-linear cohomological relation against the same classes
therefore proves their $\mathbb Q_\ell$-linear independence. This gives
\eqref{tr:mixed-bound}. The same argument on $\mathcal E$, using
Lemma~\ref{tr:actual-primitive}, gives $\dim\mathcal E\le2a_Cd_B$.
Subtracting $m_C$ in \eqref{tr:residual-decomposition} gives the other
bound in \eqref{tr:trace-bound}.

If $a_C=0$, both mixed spaces vanish. The primitive decomposition
\eqref{tr:primitive-decomposition} is positive definite. Independence
of the negative index from the polarization, and nondegeneracy of each
primitive numerical form, give the assertion for every ample class.
\end{proof}

The use of actual representatives in this proof is essential: no map
from numerical middle classes into cohomology is assumed. In particular,
the theorem does not require a codimension-two Tate or standard
conjecture. The case $d_B=0$ also shows that $C\times B$ has positive
definite primitive numerical form for every $C$ over the same
algebraically closed field, without a trace hypothesis.

\begin{proposition}[Trace-zero curves in every genus]
\label{tr:trace-zero-curves}
For every $g\ge1$ and every algebraically closed $k_0$ of characteristic
$p>0$, choose distinct $a_1,\ldots,a_{g+1}\in k_0$. Over
$k=\overline{k_0(u)}$, the equation
\begin{equation}\label{tr:explicit-curve}
 y^2+\prod_{i=1}^{g+1}(x-a_i)y=u
\end{equation}
defines a smooth projective curve $C$ of genus $g$ whose full $k/k_0$
constant trace is zero. Consequently $C\times B_k$ has positive definite
numerical primitive form for every smooth projective threefold $B/k_0$.
\end{proposition}

\begin{proof}
Let $F(x)=\prod_i(x-a_i)$. Compactify \eqref{tr:explicit-curve} as the
finite flat double cover of $\mathbb P^1_{k_0[u]}$ with algebra
$\mathcal O\oplus\mathcal O(-g-1)$ and homogeneous relation
$y^2+F_h(X,Z)y=uZ^{2g+2}$. At a finite singular point of the geometric
generic fibre, $2y+F=F'y=0$. In characteristic two, squarefreeness of
$F$ forces $y=0$ and contradicts the equation. In other characteristics,
either $y=0$ or $F'=0$; the latter forces $x,y\in k_0$ and also
contradicts the transcendence of $u$. At infinity the equation is
$v^2+F_\infty(z)v=uz^{2g+2}$ with $F_\infty(0)=1$. The points $v=0,-1$
are distinct and smooth in every characteristic. The cover algebra
gives $h^0(\mathcal O_C)=1$ and $h^1(\mathcal O_C)=g$ after algebraic
closure, proving geometric connectedness and the genus assertion.

At $u=0$ there are two rational components meeting transversely at the
$g+1$ roots of $F$, with no intersections at infinity. The total space
is regular at every node because the derivative with respect to $u$
is $-1$. This is a semistable model with graph first Betti number $g$
and zero abelian part in its normalized special fibre. Its Jacobian
is totally degenerate, and remains so after finite extension; see
\cite[\S4.5.2 and Remark~6.7]{BakerRabinoff}.

Any homomorphism from a constant abelian variety to $J(C)$ descends to
a finite extension of $k_0(u)$. Complete at a place above $u=0$. The
source has good reduction and the target is totally degenerate, so the
homomorphism is zero by \cite[Lemma~6.1(c)]{GublerTotallyDegenerate}.
This treats every field of definition of a prospective constant factor
and proves full trace zero. Apply Theorem~\ref{tr:localization}.
\end{proof}

\section{An additive invariant of constant abelian varieties}
\label{tr:section-invariant}

The trace localization can be expressed as an exact invariant of an
abelian isogeny class. We first record the coefficient-field distinction
in its construction. The projectors and initial isomorphisms are rational
cycle correspondences. Their normalization to isometries is performed
only on real numerical spaces.

\begin{lemma}[Numerical base change]\label{tr:numerical-basechange}
If $W/k_0$ is smooth projective and $k_0\subset k$ are algebraically closed,
then $N^j(W)\to N^j(W_k)$ is an isomorphism preserving intersections.
\end{lemma}

\begin{proof}
Spread a cycle over $k$ to a flat family on the constant variety over a
smooth connected parameter scheme of finite type over $k_0$, after
shrinking. The parameter scheme has a $k_0$-point. Over $k$, its given
point and this constant point are joined by a chain of curves, so the
two fibres are algebraically, hence numerically, equivalent. This proves
surjectivity. Spread a prospective complementary test cycle in the same
way. Its intersection number with a constant cycle does not change when
it is replaced by a constant member, proving injectivity as well.
\end{proof}

Let $A/k_0$ be an abelian variety. Choose a smooth projective curve $D/k_0$
whose Jacobian has $A$ as an isogeny factor, and a rational self-adjoint
weight-one projector $f$ with that image. Such choices exist by the
Jacobian-factor theorem and Poincare reducibility
\cite[Corollary~3.4 and its proof]{SchollMotives}. Since $f$ commutes with
classes from $B$ and is self-adjoint, both $fM^2(D,B)$ and
$f\mathcal E_{D,B,h}$ are nondegenerate, and
\[
 fM^2(D,B)=h fM^1(D,B)\perp f\mathcal E_{D,B,h}.
\]
Define
\begin{equation}\label{tr:delta-definition}
 \delta_B(A)=n_-(Q|f\mathcal E_{D,B,h,\mathbb R})
           =n_-(Q|fM^2(D,B)_{\mathbb R})-\dim fM^1(D,B).
\end{equation}
The second expression already shows independence from $h$ for these
choices.

\begin{lemma}[Normalization of a weight-one isomorphism]
\label{tr:real-normalization}
If $e h^1(C)$ and $f h^1(D)$ are self-adjoint curve summands with
isogenous abelian images, their associated real mixed numerical forms
are isometric by a real linear combination of rational divisor
correspondences. The isometry commutes with multiplication by $h$ and
restricts to an isometry of the residual forms.
\end{lemma}

\begin{proof}
Choose a rational correspondence isomorphism
$\alpha:e h^1(C)\to f h^1(D)$ and put $s={}^t\alpha\alpha$ in the
corner algebra $e\operatorname{End}^0(J(C))e$. Transpose is the adjoint
for the induced Jacobian polarizations. The classical Rosati trace form
on the endomorphism algebra of $J(C)\times J(D)$ is positive definite
\cite[Theorem~13.2]{MilneAV}. On the corner algebra, left multiplication
by $s$ is self-adjoint, and for $x\ne0$ its quadratic form is
\[
 \operatorname{Tr}(x^\dagger sx)
   =\operatorname{Tr}((\alpha x)^\dagger\alpha x)>0.
\]
Faithfulness of the left regular representation shows that the minimal
polynomial of $s$ has distinct positive real roots. Interpolating
$x^{-1/2}$ at those roots produces a real polynomial $r=r(s)$ with
$r={}^tr$ and $rsr=e$. Therefore $u=\alpha r$ satisfies
\[
 {}^tu\,u=e,\qquad u\,{}^tu=f.
\]
The operator $u$ is a finite real linear combination of rational
divisor-correspondence actions. The projection formula gives
$Q(ux,uy)=Q(x,{}^tu\,uy)=Q(x,y)$. It preserves mixed spaces and commutes
with $h$ because it acts on the curve factor. Consequently it also
identifies the residual perpendiculars. No rationality assertion is
made for the coefficients of $r$ or $u$.
\end{proof}

\begin{theorem}[Exact trace invariant]\label{tr:exact-invariant}
Definition~\eqref{tr:delta-definition} gives a nonnegative integer
depending only on the isogeny class of $A/k_0$. It satisfies
\begin{align}
 \delta_B(A_1\times A_2)&=\delta_B(A_1)+\delta_B(A_2),
 \label{tr:delta-additive}\\
 \nu(C\times B_k)&=\delta_B(T_C),\label{tr:exact-trace}\\
 0\le\delta_B(A)&\le2\dim(A)d_B.\label{tr:delta-bound}
\end{align}
More precisely, the residual real form of $C\times B_k$ is isometric
to the block attached to $T_C$ in any constant Jacobian realizing it.
\end{theorem}

\begin{proof}
Lemma~\ref{tr:real-normalization} proves independence of the curve,
projector and representative of the abelian isogeny class in
\eqref{tr:delta-definition}. Independence of $h$ follows from the second
expression in that definition. For $A_1\times A_2$, realize the product
as a Jacobian factor and project orthogonally onto its $A_1$-subfactor.
Its polarized complement is isogenous to $A_2$. The two self-adjoint
projectors give orthogonal decompositions of the mixed and residual
spaces, proving \eqref{tr:delta-additive}.

For \eqref{tr:exact-trace}, the trace projector is the identity on all
mixed numerical classes by Theorem~\ref{tr:localization}. Choose a
constant Jacobian factor isogenous to $T_C$.
Lemma~\ref{tr:real-normalization} identifies its residual real form
after extension to $k$ with the entire residual form of $C\times B_k$.
Lemma~\ref{tr:numerical-basechange} returns the constant form over $k_0$,
and \eqref{tr:defect-residual} proves the asserted equality.

Finally, actual representatives of a Gram basis of $f\mathcal E_{D,B,h}$
have cohomology in $fH^1(D)\otimes V_{B,h,\ell}(1)$ by
Lemma~\ref{tr:actual-primitive}. This space has dimension
$2\dim(A)d_B$. The invertible numerical Gram matrix proves independence
of those representatives over $\mathbb Q_\ell$, as in
Theorem~\ref{tr:localization}, and gives \eqref{tr:delta-bound}.
\end{proof}

Thus varying the nonconstant part of $J(C)$ cannot change the negative
index when its full constant trace is fixed up to isogeny. The integers
$\delta_B(A)$ retain the signs of the specified numerical intersection
forms; their definition does not replace those forms by an arbitrarily
chosen polarization on $A$.

%% file: sections/finite-support.tex
\section{Finite Frobenius support and a single testing curve}
\label{tr:section-finite}

We now specialize the constant field to $k_0=\overline{\mathbb F}_p$.
Fix a smooth projective connected threefold $B/k_0$. Choose a finite
field $\mathbb F_q$ defining $B$ and an ample rational class $h$, and
use geometric Frobenius $F$. With the notation of
\eqref{tr:primitive-h3}, put
\begin{equation}\label{tr:primitive-polynomial}
 P_{B,\mathrm{prim}}(u)=
 \frac{\det(u-F\mid H^3(B,\mathbb Q_\ell(1)))}
      {\det(u-F\mid H^1(B,\mathbb Q_\ell))}.
\end{equation}
Hard Lefschetz identifies this quotient with the characteristic
polynomial on $V_{B,h,\ell}$. It lies in $\mathbb Q[u]$, has degree
$d_B$, and is independent of $\ell$ and of $h$ over the chosen field.
Every root $\beta$ has all its complex absolute values equal to
$q^{1/2}$, by \cite[Theorem~(1.6)]{DeligneWeilI}; the Tate twist means
that $\beta$ need not be an algebraic integer.

Retain the integral roots, with one representative from each rational
conjugacy class. For each retained $\beta$, Honda--Tate theory supplies
a simple abelian variety $A_\beta/\mathbb F_q$ with that Frobenius
class \cite[Theorem~1(i)]{TateHonda}. Let $\mathscr S_B$ be the set of
geometric simple isogeny factors of all the $A_\beta$, with repetitions
removed. We do not require $A_\beta$ to remain simple over $k_0$.
The effective weight-one realization behind this construction is
classical; compare \cite[\S1.4]{ACMVDescending} and
\cite[Proposition~1.7]{MilneRamachandran}.

\begin{proposition}[Stable spectral support]\label{tr:stable-support}
The finite set $\mathscr S_B$ is precisely the set of geometric simple
abelian isogeny classes whose first cohomology has a Frobenius
eigenvalue in common with $V_{B,h,\ell}$ after a common finite extension
of definition. In particular, it is independent of the initial finite
field, the polarization and $\ell$, and
\begin{equation}\label{tr:support-size}
 |\mathscr S_B|\le
 \#\{\text{distinct integral roots of }P_{B,\mathrm{prim}}\}
 \le d_B.
\end{equation}
No semisimplicity of $H^3(B)$ is required.
\end{proposition}

\begin{proof}
First, if $\beta^N$ is integral for some $N\ge1$, then $\beta$ is
integral: it satisfies the monic equation $x^N-\beta^N=0$ over the
integral extension $\mathbb Z[\beta^N]$ of $\mathbb Z$.

Suppose a geometrically simple $S$ has, over $\mathbb F_{q^N}$, an
eigenvalue $\alpha=\beta^N$ in common with $V_{B,h,\ell}$. Eigenvalues
of abelian varieties are integral, so $\beta$ is one of the retained
roots. The varieties $S$ and $(A_\beta)_{\mathbb F_{q^N}}$ have a common
Frobenius root. Tate's homomorphism theorem, together with
semisimplicity for abelian varieties, gives a nonzero homomorphism
between them \cite[Theorem~1(a)]{Tate1966}. Since $S$ is geometrically
simple, Poincare reducibility makes it a factor of $A_\beta$ over that
field. Thus $S\in\mathscr S_B$.

Conversely, descend a geometric factor $S$ and an isogeny decomposition
of $A_\beta$ to a sufficiently large finite field. Every eigenvalue on
$H^1(S)$ is a power of a rational conjugate of $\beta$. All those
conjugates are roots of \eqref{tr:primitive-polynomial}; hence $S$
has the required stable collision. This description is unchanged by
further extensions of definition. It proves the asserted independence.

For each fixed root $\beta$, at most one geometric simple class can
have a matching power $\beta^N$. Indeed, two such classes can be
defined and compared over a common further extension. Their
characteristic polynomials have the common root given by that power,
and Tate's homomorphism theorem makes the two simple varieties
isogenous. Assign one matching root to each class to obtain
\eqref{tr:support-size}. Taking powers of Frobenius changes its
eigenvalues to their corresponding powers even in the presence of
Jordan blocks, so no semisimplicity for $V_{B,h,\ell}$ entered the
argument.
\end{proof}

The word ``stable'' accounts in particular for eigenvalue ratios that
become $1$ only after a finite extension. A nonintegral root cannot
acquire an integral power and never contributes to this support.

\begin{theorem}[Finite support of actual residual forms]
\label{tr:finite-formula}
Write $\mathscr S_B=\{S_1,\ldots,S_r\}$ and
$\delta_i=\delta_B(S_i)$. For every geometric simple class
$S\notin\mathscr S_B$, its entire residual numerical block is zero.
For every algebraically closed $k\supset k_0$ and every smooth
projective connected curve $C/k$,
\begin{equation}\label{tr:finite-formula-equation}
 \nu(C\times B_k)=
 \sum_{i=1}^r m_i\bigl(\operatorname{Tr}_{k/k_0}J(C)\bigr)\delta_i,
 \qquad 0\le\delta_i\le2\dim(S_i)d_B.
\end{equation}
Here $m_i$ is the ordinary isogeny multiplicity of $S_i$. In particular,
\begin{equation}\label{tr:supported-bound}
 \nu(C\times B_k)\le
 2d_B\sum_{i=1}^r m_i\bigl(\operatorname{Tr}_{k/k_0}J(C)\bigr)\dim S_i.
\end{equation}
\end{theorem}

\begin{proof}
Realize $S$ as a self-adjoint factor $f$ of the Jacobian of a constant
curve $D$. For $z\in f\mathcal E_{D,B,h}$, choose a Chow representative
and apply the actual projectors $f$ and $\Pi_1$. By
Lemma~\ref{tr:actual-primitive}, its cohomology belongs to
\[
 fH^1(D,\mathbb Q_\ell)\otimes V_{B,h,\ell}(1)
 \simeq \operatorname{Hom}(H^1(S,\mathbb Q_\ell),V_{B,h,\ell}).
\]
The isomorphism uses the polarization identity
$H^1(S)(1)\simeq H^1(S)^\vee$. Descend the curve, projector, isogeny
and actual cycle to a common finite field. The displayed map then
commutes with Frobenius. A nonzero intertwiner forces a common
eigenvalue, because its nonzero image is simultaneously a quotient of
the source and a subspace of the target. Proposition~\ref{tr:stable-support}
excludes such a collision when $S\notin\mathscr S_B$. The actual cycle
is consequently homologically zero and then numerically zero. Thus
$f\mathcal E=0$.

Decompose the full constant trace up to isogeny. Apply the additivity
and exact equality in Theorem~\ref{tr:exact-invariant}, and remove the
factors whose residual blocks have just been proved zero. This gives
\eqref{tr:finite-formula-equation}; its coefficient bounds and
\eqref{tr:supported-bound} follow from \eqref{tr:delta-bound}.
\end{proof}

Membership in $\mathscr S_B$ is a necessary spectral condition for an
actual residual block. It does not assert that the block is nonzero
or that its form has a negative direction. In particular, the
coefficients $\delta_i$ are intersection-form data and are not
determined here by the characteristic polynomial alone.

\begin{corollary}[Empty spectral support]\label{tr:empty-support}
If $P_{B,\mathrm{prim}}$ has no integral root, then
$\mathcal E_{C,B,h}=0$ for every $C$ over every algebraically closed
extension of $k_0$. In that case
\[
 P_H^2(C\times B_k)=(t-h)p_B^*P_h^1(B_k),
\]
and the primitive numerical form is positive definite for every ample
rational polarization.
\end{corollary}

\begin{proof}
The trace projector identifies the entire residual real form with a
constant Jacobian block, by Theorem~\ref{tr:exact-invariant}. Each
simple factor of that block is outside the empty set and vanishes
by Theorem~\ref{tr:finite-formula}. Apply
Proposition~\ref{tr:mixed-form}.
\end{proof}

\begin{theorem}[Uniform boundedness and one-curve testing]
\label{tr:single-test}
There is a smooth projective connected curve $D_B/k_0$ such that the
following statements are equivalent:
\begin{enumerate}
\item There is a finite upper bound for $\nu(D\times B)$ as all smooth
projective connected curves $D/k_0$ vary.
\item $\delta_i=0$ for every $S_i\in\mathscr S_B$.
\item $\nu(C\times B_k)=0$ for every algebraically closed $k\supset k_0$
and every smooth projective connected $C/k$.
\item $\nu(D_B\times B)=0$.
\end{enumerate}
When these conditions hold, the optimal bound in \textup{(i)} is zero.
The curve $D_B$ may be chosen so that $\prod_iS_i$ is an isogeny factor
of $J(D_B)$; if the set is empty, take $D_B=\mathbb P^1$.
\end{theorem}

\begin{proof}
The implications (ii)$\Rightarrow$(iii)$\Rightarrow$(i) follow from
\eqref{tr:finite-formula-equation}. Suppose (i) holds with bound $M$.
For each $i$ and each $n\ge1$, the Jacobian-factor theorem supplies
an actual smooth projective curve $D_n/k_0$ with
\[
 J(D_n)\sim S_i^n\times R_n.
\]
Its field of definition and genus may depend on $n$, as allowed in
(i). Nonnegative additivity gives
\[
 M\ge\nu(D_n\times B)
   =n\delta_i+\delta_B(R_n)\ge n\delta_i.
\]
Thus $\delta_i=0$, proving (i)$\Rightarrow$(ii).

Apply the same Jacobian-factor theorem to $\prod_i S_i$ to choose
$D_B$. If $\nu(D_B\times B)=0$, nonnegative additivity forces every
$\delta_i$ to vanish. Conversely, (ii) and
\eqref{tr:finite-formula-equation} imply (iv). The empty-set case
follows from Corollary~\ref{tr:empty-support}.
\end{proof}

This theorem reduces the product family to a finite set of actual
numerical forms, or to one existentially chosen testing curve. It does
not supply a finite uniform bound when one of their negative indices
is unknown. The family of testing products $D_n\times B$ is defined
by Jacobian factors and is distinct from the complete-intersection
amplification families considered later.

%% file: sections/spectral-exclusion.tex
\section{Complete intersections with empty integral Frobenius support}
\label{sp:sec:spectral}

Throughout this section, $k_0=\overline{\mathbb F}_p$ and cycle groups have
rational coefficients.  For a smooth projective threefold $B/\mathbb F_q$,
say that its third cohomology has \emph{empty integral support} if
\begin{equation}\label{sp:eq:empty}
 \xi/q\notin\overline{\mathbb Z}
 \quad\text{for every Frobenius eigenvalue $\xi$ on }
 H^3(B_{k_0},\mathbb Q_\ell),\qquad \ell\ne p.
\end{equation}
The rational integral characteristic polynomial is independent of $\ell$.
The proof below also shows invariance under finite extensions of the
field of definition.

\begin{theorem}\label{sp:thm:dense}
Fix $p$, positive integers $d_1,\ldots,d_r$, and suppose
$\sum_i d_i\ge r+4$.
In the parameter space of smooth three-dimensional complete intersections
of multidegree $(d_1,\ldots,d_r)$ in $\mathbb P^{r+3}_{\mathbb F_p}$,
closed points satisfying \eqref{sp:eq:empty} are Zariski dense.
For every such geometric fibre $B$, every algebraically closed extension
$k/k_0$, and every smooth projective connected curve $C/k$, all actual
mixed codimension-two cycle classes on $C\times B_k$ vanish in
prime-to-$p$ \'etale cohomology.  If $h=c_1(\mathcal O_B(1))$ and $t$
is a degree-one point class on $C$, then
\begin{equation}\label{sp:eq:rank-two}
 N^2(C\times B_k)=\mathbb Qh^2\oplus\mathbb Qth,\qquad
 P^2(C\times B_k)=0.
\end{equation}
Numerical and $\ell$-adic homological equivalence agree in codimension two
for every $\ell\ne p$, and every coefficient $\delta_B(S)$ is zero.
The primitive assertion holds for every ample rational polarization.
\end{theorem}

The selection of Frobenius polynomials uses classical monodromy and
Chebotarev arguments.  We record the combination that gives simultaneous
nonintegrality and persists under every finite extension.

\subsection{The non-special open and monodromy}

Let $U$ be the smooth complete-intersection parameter space.
Katz's theorem \cite[Theorem~1.1]{KatzNiveau} gives a nonempty open
$U^{\mathrm{ns}}$ on which the semilinear Frobenius operation on
$H^3(B,\mathcal O_B)$ is not nilpotent.  His determinant congruence
\cite[Corollary~3.0.3]{KatzNiveau} reads
\begin{equation}\label{sp:eq:determinant}
 P_B(T):=\det(1-TF_q\mid H^3(B_{k_0},\mathbb Q_\ell))
 \equiv\det(1-TF_q\mid H^3(B,\mathcal O_B))\pmod p.
\end{equation}
The right operation is the $q$-power, hence $\mathbb F_q$-linear,
operation.  It is nonnilpotent exactly when the semilinear $p$-operation
is nonnilpotent.  Therefore
\begin{equation}\label{sp:eq:modp}
 P_B(T)\not\equiv1\pmod p\qquad(B\in U^{\mathrm{ns}}).
\end{equation}
Using the whole determinant is essential: a nonnilpotent endomorphism
in dimension greater than one can have trace zero.

Remove degree-one equations and order the remaining degrees so the last
is at least two.  Fix a smooth four-dimensional partial complete
intersection $V$ defined by the other equations.  Weak Lefschetz gives
$H^3(V)=0$.  Deligne's odd-middle monodromy theorem for hypersurface
sections of degree at least two gives the full symplectic group on
$H^3(B)$; its arbitrary-characteristic form is recalled in
\cite[Introduction]{KatzPandharipande}, citing
\cite[4.4.1 and 4.4.2(a)]{DeligneWeilII}.
This subfamily lies in $U$.  Since duality bounds universal geometric
monodromy by the same symplectic group, the universal group is full
symplectic.  The scheme $U$ is a geometrically integral normal open in a
product of projective spaces.  Restriction to a nonempty open induces a
surjection on geometric fundamental groups.  The same monodromy thus
holds on $U^{\mathrm{ns}}$ and every further nonempty open.

\subsection{Selecting an irreducible Frobenius}

\begin{lemma}\label{sp:lem:local-irred}
Let $m\ge1$ and let $\Gamma$ be a compact Zariski-dense subgroup of
$\operatorname{Sp}_{2m}(\mathbb Q_\ell)$.  It is open, and every identity
neighborhood contains an element with irreducible characteristic
polynomial over $\mathbb Q_\ell$.
\end{lemma}

\begin{proof}
The Lie algebra of this closed analytic subgroup is stable under
$\operatorname{Ad}\Gamma$.  Its stabilizer is Zariski closed, so it is an
ideal of $\mathfrak{sp}_{2m}$.  It is nonzero: otherwise the subgroup is
discrete and compact, hence finite, contradicting Zariski density.
Simplicity of $\mathfrak{sp}_{2m}$ gives the full Lie algebra and openness.

Let $K/\mathbb Q_\ell$ be unramified of degree $2m$, with involution
$\sigma$.  Choose $0\ne c$ with $\sigma(c)=-c$.  The form
\[
 (x,y)\longmapsto\operatorname{Tr}_{K/\mathbb Q_\ell}(cx\sigma(y))
\]
is alternating and nondegenerate.  Its anti-invariant subspace contains
an element $a$ generating $K$: proper subfields have degree at most $m$,
and the unique degree-$m$ subfield is invariant, so none contains the
entire anti-invariant subspace.  A finite union of their proper linear
intersections cannot cover that subspace.  For sufficiently large $N$,
$u_N=\exp(\ell^Na)$ has norm one, tends to one, and generates $K$, because
the convergent logarithm recovers $\ell^Na$ in $\mathbb Q_\ell(u_N)$.
Multiplication by $u_N$ is symplectic and has irreducible characteristic
polynomial.  A symplectic basis and openness of $\Gamma$ prove the claim.
Choosing $N$ sufficiently large also handles $\ell=2$.
\end{proof}

Apply the lemma over any nonempty open $U'\subset U^{\mathrm{ns}}$.
The compact arithmetic monodromy image contains the geometric image.
By Krasner's lemma, irreducibility is open near the separable polynomial
just constructed.  Its locus in the arithmetic image is a nonempty
conjugacy-invariant open and contains the inverse image of a nonempty
union of conjugacy classes in a finite quotient.  Indeed, choose a
sufficiently small open normal subgroup, using compactness of the
conjugacy orbit.  Finite-quotient Chebotarev then supplies a closed-point
Frobenius in this locus; the finite-quotient formulation is recalled in
\cite[Introduction]{CadoretTamagawaChebotarev}.
The arithmetic quotient includes the residue-degree congruence from
the constant quotient.  Thus some fibre in every $U'$ has $P_B$
irreducible over $\mathbb Q_\ell$, hence over $\mathbb Q$.
An open over $k_0$ descends to a finite field extension, where the same
argument applies.  This proves the required density.

For the selected fibre write
$P_B(T)=\prod_j(1-\xi_jT)=1+\sum_{j\ge1}c_jT^j$.
If one $\xi_j/q$ were integral, rational irreducibility would make them
all integral.  Hence $c_j/q^j\in\mathbb Q\cap\overline{\mathbb Z}
=\mathbb Z$ for every $j$, contradicting \eqref{sp:eq:modp}.
If $(\xi/q)^e$ were integral for any $e>0$, transitivity of integrality
applied to $X^e-(\xi/q)^e$ would make $\xi/q$ integral.
This proves \eqref{sp:eq:empty} after every finite extension without
requiring irreducibility of all powers of Frobenius.

\subsection{Actual cycles over arbitrary algebraically closed extensions}

Weak Lefschetz and duality give
\begin{equation}\label{sp:eq:ci-cohomology}
 H^1(B)=H^5(B)=0,\qquad H^{2j}(B)=\mathbb Q_\ell h^j
 \quad(0\le j\le3).
\end{equation}
First let $C$ be defined over $k_0$.  An actual mixed cycle induces,
over a common finite field of definition, an intertwiner
\[
 H^1(C,\mathbb Q_\ell)\longrightarrow H^3(B,\mathbb Q_\ell)(1).
\]
The source eigenvalues are algebraic integers and the target eigenvalues
are not, including after the extension defining the cycle.
The characteristic polynomials are coprime, and their B\'ezout identity
kills the intertwiner.  Semisimplicity of Frobenius is unnecessary.

For arbitrary $C/k$, the actual trace projector of the constant-trace
theorem kills the trace-zero component in cohomology.  Place the remaining
constant weight-one factor in $J(D)$ for a smooth curve $D/k_0$.
Inclusion and splitting are induced by actual rational divisor
correspondences.  They transport the remaining cycle to $D\times B_k$
and recover its mixed cohomology on transport back.
An actual cycle on this constant variety has the class of a cycle over
$k_0$: spread its finite data over an integral finite-type parameter
scheme, shrink to a smooth connected open where the cycles are flat,
and specialize at a $k_0$-point.  Cycle-class specialization and proper
smooth base change identify the classes in the constant cohomology
local system.  The constant-curve case therefore kills the transported
class and the original mixed class.

The only remaining actual degree-four classes are combinations of
$h^2$ and $th$.  Put $v=\deg_Bh^3=\prod_i d_i$.  Their Gram matrix is
\begin{equation}\label{sp:eq:hyperbolic}
 \begin{pmatrix}0&v\\v&0\end{pmatrix}.
\end{equation}
Pairing with these actual rational cycles recovers rational coefficients.
Numerically zero cycles have both coefficients zero and are homologically
zero.  This proves $D^2$ and the numerical description for every $\ell$.
There are exactly two numerical divisor classes, by
\eqref{sp:eq:ci-cohomology}.  Their divisor Lefschetz summand in degree
four is nondegenerate of dimension two, hence equals the entire middle
numerical space.  This proves all assertions of
Theorem~\ref{sp:thm:dense}.

\begin{remark}\label{sp:rem:density-scope}
The statement gives dense closed points, not an open set all of whose
closed points have the asserted property, nor an effective bound on
residue degrees.  Non-specialness, monodromy, and Frobenius-selection
methods are classical. Chavdarov's work on irreducibility of zeta
numerators in curve families is a classical precursor
\cite{KatzIrreducibility}.
The conclusion here combines them with actual trace reduction to
determine the complete numerical and algebraic-cohomology spaces.
No abelian Hodge-type theorem enters this section.
\end{remark}

%% file: sections/prescribed-support.tex
\section{Prescribed nonempty support with positive geometric forms}
\label{sp:sec:prescribed}

An integral weight-one type can occur with arbitrarily large multiplicity
while its entire added numerical form is positive.  The construction
below identifies the sign by the exceptional intersection pairing.

\begin{theorem}\label{sp:thm:prescribed}
Let $B/k_0$ be a threefold supplied by Theorem~\ref{sp:thm:dense}.
For any finite collection of geometric simple abelian varieties $S_i/k_0$
and positive integers $m_i$, there exists a smooth connected curve
$D'\subset B$ such that $J(D')$ contains $\prod_iS_i^{m_i}$ as an
isogeny factor.  Put $\widetilde B=\operatorname{Bl}_{D'}B$.

The finite integral-Frobenius candidate support of $\widetilde B$ is
exactly the set of geometric simple isogeny factors of $J(D')$.  It
contains all prescribed types; additional types may occur.  Every
coefficient $\delta_{\widetilde B}(S)$ is zero.
For every algebraically closed extension $k/k_0$ and smooth projective
connected curve $C/k$, put
$r_C=\dim_{\mathbb Q}\operatorname{Hom}(J(C),J(D')_k)_{\mathbb Q}$.
Then for every ample rational polarization
\begin{equation}\label{sp:eq:prescribed-primitive}
 \dim P^2(C\times\widetilde B_k)=1+r_C,\qquad
 Q|_{P^2(C\times\widetilde B_k)}>0.
\end{equation}
Numerical and $\ell$-adic homological equivalence agree in codimension
two for every $\ell\ne p$.  No abelian Hodge-type theorem is required.
\end{theorem}

\subsection{An embedded curve carrying a prescribed factor}

\begin{lemma}\label{sp:lem:inverse-curve}
Let $B$ be a smooth projective connected threefold over an algebraically
closed field and $D\subset\mathbb P^3$ a smooth connected curve.
There exists a finite surjective $f:B\to\mathbb P^3$ for which
$f^{-1}(D)$ is a nonempty smooth curve.  Every connected component
maps finitely and surjectively to $D$.
\end{lemma}

\begin{proof}
Fix a very ample line bundle $L$ on $B$.  Basepoint-free ordered
quadruples of sections form a nonempty open: a common zero at a fixed
point imposes four independent conditions and the point varies in
dimension three.  The resulting morphism satisfies
$f^*\mathcal O(1)=L$.  Ampleness prevents positive-dimensional fibres,
so the proper morphism is finite and its image is all of $\mathbb P^3$.
At a specified $x\in B$, failure of transversality is given by
\[
 f(x)\in D,\qquad
 \operatorname{rank}\bigl(T_xB\longrightarrow
 N_{D/\mathbb P^3,f(x)}\bigr)\le1.
\]
The first condition has codimension two.  The complete very ample
system separates first jets, so, with the value fixed, the normal
derivative is an arbitrary $2\times3$ matrix.  Its rank-at-most-one locus
has codimension two.  The bad incidence has codimension four at $x$,
and remains proper when $x$ varies in a threefold.  Its projection to
the basepoint-free parameter open is closed by projectivity of $B$.
A general quadruple therefore avoids it.  The Jacobian criterion gives
a smooth inverse image of pure dimension one, nonempty by surjectivity.
A component has one-dimensional image under a finite morphism, hence
maps onto $D$.  The argument holds in every characteristic.
\end{proof}

Let $A=\prod_iS_i^{m_i}$.  For $\dim A=1$ take $D=A$; in higher
dimension choose a sufficiently ample smooth complete-intersection
curve in $A$; this is the classical Jacobian-factor construction
\cite[Theorem~10.1]{MilneJacobians}.
Weak Lefschetz gives $H^1(A)\hookrightarrow H^1(D)$,
so $J(D)\to A$ is surjective.  Poincar\'e reducibility makes $A$ an
isogeny factor of $J(D)$.  The curve $D$ embeds in $\mathbb P^3$:
start with a sufficiently large very ample embedding in $\mathbb P^N$
and project from a general $\mathbb P^{N-4}$ avoiding the secant and
tangent variety, of dimension at most three.
Apply Lemma~\ref{sp:lem:inverse-curve} and choose a connected component
$D'$ of the inverse image.  Pullback and norm satisfy
\[
 (f|_{D'})_*(f|_{D'})^*=[\deg(D'/D)]
\]
on $J(D)$, including for inseparable maps.  Thus $J(D)$ and $A$ are
isogeny factors of $J(D')$.  All data descend to a finite field.
For an empty prescribed list, begin with any positive-genus curve if
a nonempty table is desired.

\subsection{The entire middle form}

The cohomological blowup formula gives
\begin{equation}\label{sp:eq:blowup-H3}
 H^3(\widetilde B)=H^3(B)\oplus H^1(D')(-1),\qquad
 H^1(\widetilde B)=0,\qquad \rho(\widetilde B)=2.
\end{equation}
After twisting by one, exactly the second summand has integral
Frobenius roots.  Honda--Tate and passage to geometric factors identify
the support in Theorem~\ref{sp:thm:prescribed}.

Put $X=C\times B_k$, $\widetilde X=C\times\widetilde B_k$, and
$T=C\times D'_k$.  The map $\pi:\widetilde X\to X$ is the blowup of
the smooth codimension-two center $T$.  Write $j:E\hookrightarrow
\widetilde X$, $q:E\to T$, and $\xi=c_1(\mathcal O_E(1))$.
The actual Chow blowup formula \cite[\S6.7]{Fulton} descends to
\begin{equation}\label{sp:eq:blowup-form}
 N^2(\widetilde X)=\pi^*N^2(X)\perp j_*q^*N^1(T),\qquad
 (j_*q^*u,j_*q^*v)_{\widetilde X}=-(u,v)_T.
\end{equation}
Indeed, $j^*j_*=-\xi$ and $q_*\xi=1$ give the second identity;
projection formula gives orthogonality.  The inverse operations are
actual pushforward, pullback and exceptional operations.  Testing
separately against the two summands shows that the Chow decomposition
descends to numerical groups, without a numerical--homological
assumption.

The divisor group of $T$ has rank $2+r_C$, with mixed part
$\operatorname{Hom}(J(C),J(D')_k)_{\mathbb Q}$.  Surface Hodge index gives
inertia $(1,1+r_C)$, where entries denote the positive and negative
indices.  Its mixed part is negative definite.  The old middle form has
inertia $(1,1)$ by \eqref{sp:eq:hyperbolic}.  Thus
\begin{equation}\label{sp:eq:whole-inertia}
 \operatorname{inertia}(N^2(\widetilde X))=(2+r_C,2).
\end{equation}
Since $\rho(\widetilde X)=3$, its divisor Lefschetz summand for any
ample rational polarization has inertia $(1,2)$.  The primitive
complement has inertia $(1+r_C,0)$, proving
\eqref{sp:eq:prescribed-primitive}.

If a middle cycle on $\widetilde X$ is numerically zero, its old
component is numerically zero on $X$ and its exceptional component is a
numerically zero divisor on $T$.  Theorem~\ref{sp:thm:dense} and
numerical--homological equivalence for divisors kill their classes.
The actual blowup operations then prove $D^2(\widetilde X)$.
The finite-support formula, applied to all test curves, now gives
$\delta_{\widetilde B}(S)=0$ for every $S$.  Equivalently, the added
mixed block in \eqref{sp:eq:blowup-form} is directly positive.
This proves Theorem~\ref{sp:thm:prescribed}.

\begin{corollary}\label{sp:cor:large-space}
For pairwise nonisogenous $S_i$, the construction admits a test curve
$D$ for which
\[
 \dim P^2(D\times\widetilde B)\ge
 1+\sum_i m_i^2\dim_{\mathbb Q}\operatorname{End}^0(S_i).
\]
\end{corollary}
\begin{proof}
Both Jacobians contain $A=\prod_iS_i^{m_i}$ up to isogeny.
Rational splittings embed $\operatorname{End}^0(A)$ in
$\operatorname{Hom}^0(J(D),J(D'))$, with the displayed dimension.
Apply \eqref{sp:eq:prescribed-primitive}.
\end{proof}

The construction determines the sign on the new threefold by an actual
exceptional intersection calculation.  Occurrence of the same abstract
isogeny type on an unrelated threefold does not determine its coefficient.

%% file: sections/ambient-refinement.tex
\section{Positive ambient sectors and a smaller obstruction support}
\label{sp:sec:ambient}

Only the codimension-two part of the external input
$\mathrm{AVH}$ from Section~\ref{sec:external-inputs} is used here:
if $G$ has
dimension $d\ge4$, $\Theta$ is ample, and $0\ne u\in N^2(G)$ satisfies
$\Theta^{d-3}u=0$, then $\deg(u^2\Theta^{d-4})>0$.
The statements invoking this input identify its precise role.

\subsection{An actual Abel comparison}

For a curve $C$ of genus $g\ge1$, write $J=J(C)$, let $a_C:C\to J$
be an Abel map, and let $\theta$ be the principal polarization.
The Poincar\'e formula gives $(a_C)_*[C]=\theta^{g-1}/(g-1)!$
cohomologically and numerically.  No equality in the full Chow ring is
needed.  The classical algebraic Lefschetz inverse on $J$ gives the
actual divisor correspondence
\[
 \gamma=(g-1)!\,\Lambda_J\circ\Gamma_{a_C}\circ\pi_1^C
 \in CH^1(C\times J)_{\mathbb Q}
\]
inverse to $a_C^*$ on $H^1$; here $\Lambda_J$ induces the inverse of
$\theta^{g-1}:H^1(J)\to H^{2g-1}(J)$.
For $g=1$ this is the identity.  See
\cite[\S\S6--7]{MilneJacobians} for the Jacobian normalization.

\begin{lemma}\label{sp:lem:abel-comparison}
Let $A$ be an abelian $n$-fold, $n\ge3$, and $h$ an ample rational
divisor.  Suppose an actual mixed $W\in CH^2(C\times A)$ has cohomology
in $H^1(C)\otimes\ker(h^{n-2}:H^3(A)\to H^{2n-1}(A))$.
For $U=(\gamma\times1_A)_*W$ and $\Theta=\theta+h$, the class $U$
is primitive and
\begin{equation}\label{sp:eq:abel-coefficient}
 \deg_{J\times A}(U^2\Theta^{g+n-4})
 =\frac{(g+n-4)!}{(n-3)!}\deg_{C\times A}(W^2h^{n-3}).
\end{equation}
Under \(\mathrm{AVH}\) this expression is strictly positive when $W$ is
numerically nonzero.
\end{lemma}

\begin{proof}
Every term of $\Theta^{g+n-3}U$ has exponent at least $g$ on the
$H^1(J)$ factor or at least $n-2$ on the primitive $H^3(A)$ factor.
Thus it vanishes.  Actual pullback by $a_C\times1_A$ recovers the
mixed cohomology and numerical class of $W$.  Projection formula gives
\[
 \deg(W^2h^{n-3})
 =\frac1{(g-1)!}\deg(U^2\theta^{g-1}h^{n-3}).
\]
Only $(g-1,n-3)$ survives in the binomial expansion of
$\Theta^{g+n-4}$.  Its coefficient proves
\eqref{sp:eq:abel-coefficient}.  Numerical vanishing of $U$ would imply
that of its actual pullback $W$, so \(\mathrm{AVH}\) gives the strict sign.
\end{proof}

\subsection{Removing the ambient contribution}

Let $B$ be a smooth projective threefold and $i:B\to A$ finite onto its
image, with $A$ an abelian $n$-fold.  Assume
\begin{equation}\label{sp:eq:ambient-hypotheses}
 \operatorname{cl}(i_*[B])=m h^{n-3},\quad m>0,\qquad
 i^*:H^1(A,\mathbb Q_\ell)\xrightarrow{\sim}H^1(B,\mathbb Q_\ell).
\end{equation}
These hold for a smooth three-dimensional complete intersection of
divisors $d_jh$ in $A$.  Put $h_B=i^*h$.
Choose a symmetric actual $\Lambda_{A,3}\in CH^3(A\times A)_{\mathbb Q}$
inducing $(h^{n-3})^{-1}$ on $H^{2n-3}(A)$; the classical abelian
Lefschetz inverse can be averaged with its transpose.  Define
\begin{equation}\label{sp:eq:ambient-projector}
 \Psi=m^{-1}\Lambda_{A,3}i_*,
 \qquad P=i^*\Psi=m^{-1}i^*\Lambda_{A,3}i_*.
\end{equation}
Since $i_*i^*=m h^{n-3}$, the operator $P$ is the self-adjoint
projection on $H^3(B)$ onto $i^*H^3(A)$, with nondegenerate kernel
\begin{equation}\label{sp:eq:vanishing}
 V=\ker\bigl(i_*:H^3(B)\to H^{2n-3}(A)(n-3)\bigr).
\end{equation}
The $H^1$ assumption and duality make
$i_*:H^5(B)\to H^{2n-1}(A)(n-3)$ an isomorphism.
For $v\in V$, projection formula gives $i_*(h_Bv)=h i_*v=0$;
therefore $V\subset P^3_{h_B}(B)$.

On actual mixed representatives these cohomological identities imply
numerical identities.  Thus $P$ is a self-adjoint numerical idempotent
on $M^2(C,B)$ and fixes $h_BM^1(C,B)$.
Writing $\mathcal E_{C,B,h_B}$ for the residual mixed space gives
\begin{equation}\label{sp:eq:ambient-split}
 \mathcal E_{C,B,h_B}=P\mathcal E_{C,B,h_B}\perp\mathcal K_{C,B},
 \qquad\mathcal K_{C,B}=(1-P)M^2(C,B).
\end{equation}
Both summands are nondegenerate, and $\mathcal K_{C,B}$ has actual
representatives with cohomology in $H^1(C)\otimes V$.

\begin{theorem}\label{sp:thm:ambient-positive}
Assume \eqref{sp:eq:ambient-hypotheses} and \(\mathrm{AVH}\).
The sector $P\mathcal E_{C,B,h_B}$ is positive definite.
For an actual residual representative $Z$ of $z$ in this sector, put
$W=\Psi_*Z$ and $U=(\gamma\times1_A)_*W$.  If $g\ge1$, then
\begin{equation}\label{sp:eq:ambient-positive}
 \deg_{C\times B}(z^2)
 =m\frac{(n-3)!}{(g+n-4)!}
 \deg_{J(C)\times A}(U^2(\theta+h)^{g+n-4}).
\end{equation}
For nonzero $z$, the primitive numerical class $U$ is nonzero.
\end{theorem}

\begin{proof}
Since $Pz=z$, one has $i^*W\equiv Z$.
Choose the actual residual representative with
$h_B\operatorname{cl}(Z)=0$.
The definition of $\Psi$ and the Lefschetz inverse give
\[
 m h^{n-3}\operatorname{cl}(W)=i_*\operatorname{cl}(Z),\qquad
 m h^{n-2}\operatorname{cl}(W)
       =i_*(h_B\operatorname{cl}(Z))=0.
\]
Thus
Lemma~\ref{sp:lem:abel-comparison} applies.  Also
$\deg(z^2)=m\deg(W^2h^{n-3})$ by projection formula.
These prove the equality.  If $U\equiv0$, successive actual pullbacks
make $W$ and $z$ zero.  \(\mathrm{AVH}\) now gives strict positivity.
For genus zero the mixed sector is zero.
\end{proof}

\begin{corollary}\label{sp:cor:smaller-support}
Assume the preceding theorem over $k_0=\overline{\mathbb F}_p$ and put
$v_0=\dim V=b_3(B)-b_3(A)$.  For every curve over an algebraically
closed extension, with constant trace $T$, one has
\[
 \nu(C\times B_k)=n_-(\mathcal K_{C,B}),\qquad
 \dim\mathcal K_{C,B}\le2\dim(T)v_0.
\]
The finite geometric support $\mathscr S_V$ formed from the integral
Frobenius roots on $V(1)$ satisfies
\begin{equation}\label{sp:eq:smaller-support}
 \delta_B(S)=0\ (S\notin\mathscr S_V),\qquad
 |\mathscr S_V|\le v_0,\qquad
 \delta_B(S)\le2\dim(S)v_0.
\end{equation}
If $V=0$, or if its untwisted Frobenius polynomial is rationally
irreducible and has a root of $q$-normalized $p$-adic slope less than
one, all coefficients vanish.
\end{corollary}

\begin{proof}
The trace projector commutes with $P$ and the ambient sector is positive.
A nondegenerate rational Gram matrix of actual classes in $\mathcal K$
makes their cohomology classes linearly independent, giving the stated
dimension bound.  After selecting a simple curve factor $S$, actual
projected cycles give intertwiners $H^1(S)\to V(1)$.
The finite-support argument applies to this smaller target, including
all field extensions and root-of-unity collisions.
The polynomial on $V(1)$ is rational and independent of $\ell$: it is
the quotient of the third-cohomology polynomials on $B$ and $A$ supplied
by the actual direct sum.  In the last case rational irreducibility
propagates nonintegrality of a divided root to all conjugates, so the
support is empty.
\end{proof}

%% file: sections/coefficient-laws.tex
\section{Functorial laws for each obstruction coefficient}
\label{sp:sec:coefficient-laws}

The following laws retain the actual weight-one projector selecting an
individual isogeny coefficient.

\begin{proposition}\label{sp:prop:coefficient-laws}
For every abelian variety $S$ over the constant field:
\begin{enumerate}
\item If $f:Y\to B$ is a finite surjection of smooth projective
threefolds, then $\delta_B(S)\le\delta_Y(S)$.
\item If $\widetilde B\to B$ is the blowup of a smooth curve or point,
then $\delta_{\widetilde B}(S)=\delta_B(S)$.
\item If $B$ is a projective-line bundle over a smooth projective
surface, then $\delta_B(S)=0$.
\end{enumerate}
These statements do not use \(\mathrm{AVH}\).
\end{proposition}

\begin{proof}
For (1), choose a constant curve and a self-adjoint weight-one projector
$e$ realizing $S$.  For an ample $h$ on $B$, its pullback $f^*h$ is ample.
Pullback on the product with the test curve preserves the mixed
primitive kernel, commutes with $e$, is injective by
$f_*f^*=\deg(f)$, and multiplies the form by $\deg(f)>0$.
Negative index cannot decrease.  This includes inseparable finite maps.

For a smooth curve center $D$ in (2), the exceptional mixed part of
the product blowup gives
\[
 M^2(C,\widetilde B)=M^2(C,B)\perp
       \bigl(M^1(C,D),-Q_{C\times D}\bigr),\qquad
 M^1(C,\widetilde B)=M^1(C,B).
\]
The added part is positive definite by the surface Hodge index theorem
and exceptional self-intersection, as in \eqref{sp:eq:blowup-form}.
All these operations commute with $e$.
Apply $\delta_B(S)=n_-(eM^2)-\dim(eM^1)$.
For a point center the additional middle Chow summands come from
$CH^1(C)$ and $CH^0(C)$; their numerical images are killed by the
weight-one projector.  Neither mixed group changes.

For (3), more generally let $p:Y=\mathbb P(\mathcal G)\to T$ be a
projective-line bundle over a smooth projective threefold.  In the
quotient convention put
$\eta=c_1(\mathcal O_Y(1))-\frac12p^*c_1(\mathcal G)$.
Then
\[
 N^2(Y)=p^*N^2(T)\oplus\eta p^*N^1(T),\qquad
 p_*\eta=1,\quad p_*\eta^2=0.
\]
Both diagonal pairings vanish and the off-diagonal pairing is the
perfect numerical pairing on $T$.
The middle inertia is $(\rho(T),\rho(T))$, whereas
$\rho(Y)=\rho(T)+1$.
Removing the divisor Lefschetz summand leaves primitive inertia
$(\rho(T)-1,0)$.  If $B\to S_0$ is the given bundle over a surface,
take $T=C\times S_0$ for every test curve and use the trace formula.
\end{proof}

\begin{corollary}\label{sp:cor:closure}
Under \(\mathrm{AVH}\), all coefficients vanish for abelian threefolds and
products of three smooth projective curves.  Together with
projective-line bundles over smooth surfaces, these examples remain
zero-coefficient examples under successive smooth point or curve
blowups and smooth finite surjective images.
In particular $\delta_{\operatorname{Sym}^3D}(S)=0$ for every smooth
projective connected curve $D$.
\end{corollary}

\begin{proof}
For abelian threefolds use Lemma~\ref{sp:lem:abel-comparison} with $n=3$.
For products of three curves apply the complete primitive calculation
on four curves; the four-odd sector is its stated use of \(\mathrm{AVH}\).
Proposition~\ref{sp:prop:coefficient-laws} gives the closure operations.
Finally $D^3\to\operatorname{Sym}^3D$ is finite and the symmetric power
of a smooth curve is smooth in every characteristic.
\end{proof}

The ambient identity \eqref{sp:eq:ambient-positive} and the exceptional
identity \eqref{sp:eq:blowup-form} provide geometric signs on actual
forms.  An abstract symmetric isogeny or integral weight-one spectrum
by itself supplies neither identity.

%% file: sections/power-sections.tex
\section{Selected fourfold sections and the complete residual}
\label{mo:sec-selector}

We first fix the complete-intersection construction used in the applications.
Throughout this section, \(X\) is a smooth projective connected fourfold,
\(h\) is a very ample integral divisor class, and
\[
 v=\deg_Xh^4,\qquad
 \rho=\dim N^1(X),\qquad s_X=\dim N^2(X).
\]
Numerical groups have rational coefficients.  Put
\[
 M=X^n,\quad H=\sum_{i=1}^nh_i,\quad
 d=4n-4,\quad h_i=p_i^*h.
\]
An \emph{admissible section} is a smooth integral complete intersection
\(i:Y\hookrightarrow M\) of \(d\) members of \(|bH|\), for which
\(\operatorname{Pic}(M)\to\operatorname{Pic}(Y)\) is an isomorphism and
every \(f_i=p_i|_Y\) is finite and surjective.  We distinguish these
ordinary sections from constructions equipped with a free involution.

\begin{lemma}\label{mo:admissible}
For every \(n\ge2\) and every sufficiently large \(b\), admissible
sections form a nonempty open set of the successive section parameters.
Their fundamental class and the degrees of their factor maps are
\[
 [Y]=b^dH^d,\qquad
 e:=\deg(f_i)=
 b^d\frac{d!}{(4!)^{n-1}}v^{n-1}.
\]
\end{lemma}

\begin{proof}
The class \(H\) is very ample.  Bertini and connectedness give smooth
integral successive sections.  Choose \(b\) so large that
\(H^j(M,\mathcal O_M(-kbH))=0\) for every \(k\ge1\) and \(j<4n\);
duality and Serre vanishing permit one choice for all \(k\).
The divisor sequences propagate the required vanishings down the
successive smooth cuts.  The Picard restriction theorem
\cite[Expos\'e XII, Corollaire 3.6]{moSGA2} applies down to dimension four.
It also gives an isomorphism on numerical divisors.  If a divisor
restricts numerically to zero at one cut, its intersection with the
appropriate powers of that cut and its own square vanish; the
divisor index theorem makes it numerically zero on the preceding
variety.  Surjectivity follows from the Picard isomorphism.

The finite-projection condition can be imposed at the same time.
On each positive-dimensional irreducible component of a fibre, the
degree-\(b\) hyperplane system has restriction rank at least \(b+1\):
products of hyperplanes separate any \(b+1\) distinct points on that
component.  Components of fibres are parameterized, after finitely many
locally closed stratifications, by spaces finite over the corresponding
strata of the four-dimensional base.  Thus, if \(b+1>4\), the parameters
containing any such component lie in a proper closed subset.  At every
cut one can avoid these subsets for all \(n\) projections.  Positive
fibre dimensions drop at each step, so the final projections are proper
and quasi-finite, hence finite.  Their top intersection degree is \(e>0\),
which proves surjectivity.  The multinomial expansion of \(b^dH^d\)
gives the stated degree.  These arguments impose finitely many
nonempty open conditions and do not require separability of the maps.
\end{proof}

\subsection{A residual defined by all numerical middle cycles}

Write \(U=\{D\in N^1(X):\deg_X h^3D=0\}\) and
\(g(D,E)=\deg_Xh^2DE\).  The divisor index theorem makes \(g|_U\)
negative definite.  Let \(\mathcal A_n\) be the span of the factor
divisors on \(Y\), and let \(\mathcal M_n\) be the mixed divisor space,
the kernel of restriction to the individual factors on \(X^n\).
The Picard isomorphism identifies
\[
 N^1(Y)=\mathcal A_n\oplus\mathcal M_n,\qquad
 \dim\mathcal A_n=n\rho,\qquad
 m_n:=\dim\mathcal M_n=\rho(Y)-n\rho.
\]
The complete external middle space is
\[
 \mathcal E_n=
 \left\langle f_i^*N^2(X),\
       f_i^*D\,f_j^*E:\ i<j,\ D,E\in N^1(X)\right\rangle.
\]

\begin{proposition}\label{mo:external}
For every admissible section, \(\mathcal E_n\) is nondegenerate of
dimension \(ns_X+\binom n2\rho^2\).  Its primitive part has an
orthogonal decomposition
\[
 \mathcal E_n\cap P_H^2(Y)
   =\mathop{\perp}_{i=1}^nf_i^*P_h^2(X)\ \perp\ \mathcal G_n,
 \qquad
 \mathcal G_n>0,\quad
 \dim\mathcal G_n=\binom n2\rho^2.
\]
Each old primitive form is multiplied by \(e\).  The space
\(H\mathcal M_n\) is negative definite and orthogonal to
\(\mathcal E_n\).  Consequently
\begin{equation}\label{mo:eq-residual}
 \mathcal R_n=(\mathcal E_n\oplus H\mathcal M_n)^\perp
   \subset P_H^2(Y),\qquad
 \nu(Y)=n\nu(X)+n_-(\mathcal R_n).
\end{equation}
The orthogonal complement is taken in the entire \(N^2(Y)\).
\end{proposition}

\begin{proof}
All pairings are computed as \(b^d\deg_M(zwH^d)\).
The old primitive blocks are mutually orthogonal and have form \(eQ_X\).
For \(i<j\) define \(w_{ij},u_{ij}(D,E)\), and for \(i\ne j\) define \(v_{i,j}(D)\), where \(D,E\in U\):
\[
 w_{ij}=h_ih_j-\tfrac23(h_i^2+h_j^2),\qquad
 v_{i,j}(D)=D_i(h_j-2h_i),\qquad
 u_{ij}(D,E)=D_iE_j.
\]
These are primitive against every external divisor.
For example, the coefficients of
\(\deg_M D_iE_i h_jH^{d+1}\) and
\(\deg_M D_iE_i h_iH^{d+1}\) have ratio \(2:1\), proving the
assertion for \(v_{i,j}\).  The analogous cancellation for \(w_{ij}\)
uses the exponent patterns \(3\) and \(2+1\).

Let \(B_n\) be the unsigned vertex-edge incidence matrix of the
complete graph on \(n\) vertices.  Direct multinomial expansion gives
\begin{align*}
 Q_Y|_{\langle w_{ij}\rangle}
   &=\frac{ev}{9}(6I+4B_n^{\mathsf t}B_n),\\
 Q_Y(v_{i,j}(D),v_{i,k}(E))
   &=-e\,g(D,E)(2\delta_{jk}+4),\\
 Q_Y(u_{ij}(D,E),u_{ij}(D',E'))
   &=\frac{6e}{v}\,g(D,D')g(E,E').
\end{align*}
The sectors displayed here are mutually orthogonal.  A factor
containing a single \(D\in U\), or a single old primitive middle
class, contributes a zero integral; this proves the cross-sector
vanishings.  The three forms are positive definite.  Their dimensions
sum to
\[
 \binom n2+n(n-1)(\rho-1)+\binom n2(\rho-1)^2
   =\binom n2\rho^2.
\]

It remains to test mixed divisors.  An actual line bundle normalized
to be trivial on each factor has first Chern class in
\(\bigoplus_{a<b}H^1(X_a)\otimes H^1(X_b)\).
Every external middle cycle has even degree on each factor.  Thus
its pairing with \(H\) times a mixed divisor vanishes by parity.
This proves full primitivity of the displayed positive classes and
\(\mathcal E_n\perp H\mathcal M_n\).

The external divisor subspace contains \(H\); the divisor index
theorem gives its Lefschetz image inertia \((1,n\rho-1)\).
The positive classes above, the \(n\) old primitive blocks, and this
Lefschetz image give a nondegenerate subspace of dimension
\(ns_X+\binom n2\rho^2\), the elementary upper bound from the
generators of \(\mathcal E_n\).  Hence they exhaust it.
The space \(H\mathcal M_n\) is orthogonal to \(H^2\) and is therefore
negative definite.  Taking the orthogonal complement of the entire
divisor Lefschetz space in \(N^2(Y)\) now gives
\eqref{mo:eq-residual}.
\end{proof}

\subsection{Removing vanishing cycle classes by Frobenius selection}

\begin{theorem}\label{mo:selector}
Suppose \(X\) is defined over \(\overline{\mathbb F}_p\).
For every positive \(n\) divisible by four and every sufficiently
large even \(b\), there is an admissible section \(Y\) such that the
orthogonal vanishing space
\[
 \operatorname{Ev}^4(Y)=
 \bigl(i^*H^4(X^n,\mathbb Q_\ell(2))\bigr)^\perp
 \subset H^4(Y,\mathbb Q_\ell(2))
\]
has no root-of-unity Frobenius eigenvalue, for every \(\ell\ne p\).
In particular,
\begin{equation}\label{mo:eq-ambient}
 \operatorname{cl}(\mathrm{CH}^2(Y)_{\mathbb Q})
       \subset i^*H^4(X^n,\mathbb Q_\ell(2)).
\end{equation}
The threshold for \(b\) may depend on \(X,h,n\).
\end{theorem}

\begin{proof}
Make the first \(d-1\) cuts over a finite field, after extension,
obtaining a smooth fivefold \(V\) with every projection fibre of
dimension at most one.  Embed \(V\) by the restriction of the Segre
embedding defined by \(H\).  The final cut can be taken from the
universal degree-\(b\) hypersurface system in this projective
embedding; every such equation is the restriction of an ambient
section of \(bH\).  No surjectivity of a restriction map on spaces
of sections is required.  Smoothness, integrality and finite
projections hold on a nonempty open by Lemma~\ref{mo:admissible}.

The vanishing representation for this last cut has geometric
monodromy \(O(N)\) by Katz--Pandharipande
\cite[Corollary 3]{KatzPandharipande}; the ambient dimension is
five and \(b\ge3\), so the cubic-surface exception does not occur.
That corollary allows characteristic two.  Weak and hard
Lefschetz identify its vanishing space with the displayed one.
Restriction to a nonempty parameter open preserves geometric
monodromy.

The rank \(N=b_4(Y)-b_4(X^n)\) is even.  Indeed, writing
\(\beta_j=b_j(X)\), K\"unneth gives
\begin{align*}
 b_4(X^n)={}&n\beta_4+n(n-1)\beta_3\beta_1
      +\binom n2\beta_2^2\\
 &+3\binom n3\beta_2\beta_1^2+\binom n4\beta_1^4.
\end{align*}
Here \(\beta_1\) is even and \(4\mid n\).  Every term is even.
On the other hand, the tangent-bundle formula gives
\[
 \chi(Y)=\deg_M(bH)^d
       \left[\frac{c(T_M)}{(1+bH)^d}\right]_4.
\]
It is even when \(b\) is even.  Poincar\'e duality gives
\(\chi(Y)\equiv b_4(Y)\pmod2\), proving the claim.

The twisted arithmetic monodromy lies in \(O(N)\) and contains
the full geometric group.  A closed fibre has a rational
coefficient-independent vanishing characteristic polynomial of
degree \(N\), obtained by dividing the middle polynomial by
the ambient one.  Its possible root-of-unity roots belong to the
finite set \(\{\zeta:[\mathbb Q(\zeta):\mathbb Q]\le N\}\).
In the even-dimensional group \(SO(N)\), the condition excluding
all these roots is a nonempty Zariski open: a maximal torus has
reciprocal eigenvalue pairs, which can avoid a finite set.
Let \(\Gamma\) be the compact arithmetic image.  Geometric
Zariski density implies that the specified open meets
\(\Gamma\).  Its intersection with \(\Gamma\) is an
\(\ell\)-adic open invariant under conjugation.  Choose an open
normal subgroup \(K\) of \(\Gamma\) and a coset \(gK\) contained
in this intersection.  The union of its conjugates is still
contained in the intersection and is the preimage of a
conjugacy-stable subset of the finite quotient \(\Gamma/K\).
Chebotarev for this finite quotient supplies a closed parameter
point in the required set.  The parameter space was already
restricted to the prescribed geometric good locus.  This is the finite
root-exclusion argument of de Jong--Katz
\cite[\S6.9 and Lemma 6.10]{moDeJongKatz}, applied to the preceding
fivefold family.

An actual geometric cycle is defined over a finite extension and
its twisted class is fixed by a Frobenius power.  Its vanishing
component must therefore be zero.  The rational characteristic
polynomial gives the same exclusion for every coefficient prime.
Raising Frobenius to a positive power preserves the exclusion,
so later field extensions cause no change.
\end{proof}

We call a section supplied by Theorem~\ref{mo:selector}
\emph{selected}.  The term refers to the stated spectral condition,
not to every smooth member.  Ambientness in
\eqref{mo:eq-ambient} is a cohomological assertion: recovering an
ambient algebraic cycle still requires an actual inverse to the
relevant intersection operator.  The distinction is already
explicit in \cite[Remark 4.4]{moDeJongKatz}; the constructions below
supply that inverse in the cases used here.

%% file: sections/tensor-remainders.tex
\section{Positive four-factor classes and a cubic residual bound}
\label{mo:sec-tensor}

Two external abelian results will be used at explicitly indicated
steps. Denote by \(\mathrm{AVH}\) the Hodge standard theorem for
abelian varieties in every dimension, and by \(\mathrm{AVD}_\ell\)
the equality of numerical and \(\ell\)-adic homological equivalence
on them. The CM Hodge theorem of OpenAI, as presented also by
van Hoften--Sempliner \cite[Theorem I and \S1.1.2]{moVanHoftenSempliner},
combined with Milne \cite[Theorem 3.3]{moMilnePolarizations},
gives these inputs. Milne's January 2027 report
\cite[Theorem 3.6]{moMilne2027} states the resulting Hodge theorem.
Their deep proofs are external to the constructions here.

\subsection{Actual support projections}

Fix \(x\in X\), and let \(c_i:X^n\to X^n\) replace coordinate \(i\)
by \(x\). The commuting Chow pullbacks preserve numerical
equivalence. Set
\[
 q_I=\prod_{i\in I}(1-c_i^*)\prod_{i\notin I}c_i^*,\qquad
 E_m=\operatorname{im}\left(
 \prod_{i=1}^m(1-c_i^*):N^2(X^m)\to N^2(X^m)\right).
\]

\begin{lemma}\label{mo:support}
There is a direct sum
\[
 N^2(X^n)=
 \bigoplus_{\substack{\varnothing\ne I\subset\{1,\ldots,n\}\\|I|\le4}}
 p_I^*E_{|I|},\qquad
 \dim N^2(X^n)=\sum_{m=1}^4\binom nm e_m,\quad e_m=\dim E_m.
\]
The possible degree patterns on active factors are
\[
 4;\qquad (3,1),(2,2),(1,3);\qquad
 (2,1,1)\text{ and its permutations};\qquad(1,1,1,1).
\]
The lower support summands need not be mutually orthogonal.
\end{lemma}
\begin{proof}
The \(q_I\) are mutually annihilating idempotents with sum one.
The factor projection and its section inserting \(x\) identify
\(\operatorname{im}q_I=p_I^*E_{|I|}\), with injective pullback.
Apply the actual projectors to a Chow representative. Each active
coordinate has positive cohomological degree. More than four
cannot occur in degree four, so the projected cycle is
homologically and hence numerically zero. The empty support is
zero because \(N^2(\operatorname{Spec}k)=0\).
\end{proof}

This is the elementary pointed-motive decomposition; the next
statements concern its sign and its realization on \(Y\).

\subsection{A positive block with an actual projector}

The classical Picard--Albanese correspondences
\cite[\S4.3 and Theorem 4.4]{SchollMotives} supply a symmetric actual
correspondence \(S\in\mathrm{CH}^1(X\times X)_{\mathbb Q}\)
whose only nonzero cohomological action is
\((h^3)^{-1}:H^7(X)\to H^1(X)\). Sandwich the degree-one inverse
between the transposed degree-one and degree-seven projectors and
symmetrize to obtain this choice. For a smooth
complete-intersection curve \(j:C\hookrightarrow X\) of class
\(h^3\), the actual correspondence \(r=Sj_*\) satisfies
\(rj^*=1\) on \(H^1(X)\). Define
\[
 q_4(z,w)=\deg_{X^4}\left(zw\prod_{i=1}^4h_i^3\right)
 \qquad (z,w\in E_4).
\]

\begin{lemma}\label{mo:four-sign}
Using \(\mathrm{AVH}\), the form \(q_4\) is positive definite.
On an admissible section the pullback has coefficient
\[
 a_n=b^d\frac{d!\,v^{n-4}}{(3!)^4(4!)^{n-4}}>0
 \qquad(n\ge4).
\]
Different four-element supports are orthogonal, and each is
orthogonal to every support with at most three active factors.
\end{lemma}
\begin{proof}
Restriction gives actual classes \(z_C,w_C\) on \(C^4\), pure of
type \(1111\), with \(q_4(z,w)=\deg_{C^4}(z_Cw_C)\).
The actual \(r^{\otimes4}\) recovers \(z,w\) cohomologically and
numerically, so numerical nonvanishing survives restriction.

Let \(J=J(C)\), \(g=\dim J\); for \(g=0\) the block vanishes.
The Abel map and its algebraic degree-one inverse give an actual
correspondence \(C\rightsquigarrow J\), inverse on \(H^1\).
It carries \(z_C\) to an actual \(U\) on \(J^4\), pure in
\(H^1(J)^{\otimes4}\), and Abel pullback recovers \(z_C\).
For the product principal polarization \(\Theta\),
\(\Theta^{4g-3}U=0\), since at most \(g-1\) polarization powers
act on each degree-one factor. Poincar\'e's formula gives
\begin{equation}\label{mo:eq-four-abel}
 \deg_{J^4}(U^2\Theta^{4g-4})
       =(4g-4)!\deg_{C^4}(z_C^2).
\end{equation}
Actual pullback retains numerical nonvanishing, so
\(\mathrm{AVH}\) proves positivity.
On \(Y\), the exponents of \(h\) are three on the active
factors and four elsewhere, giving \(a_n\). For distinct supports
an unmatched odd factor has zero integral against every even
power of \(h\), proving the orthogonalities.
\end{proof}

\begin{theorem}\label{mo:quartic-projector}
Assume \(\mathrm{AVH}\).
For \(|I|=4\), put
\[
 F_I=p_Ii,\qquad \Gamma_I=S^{\otimes4}(F_I)_*,\qquad
 P_I=a_n^{-1}F_I^*\Gamma_I.
\]
These actual correspondences induce self-adjoint idempotents on
\(N^2(Y)\), with \(P_IP_J=0\) for \(I\ne J\), and
\[
 \operatorname{im}P_I=F_I^*E_4,\qquad
 Q_Y(F_I^*z,F_I^*w)=a_nq_4(z,w).
\]
The sum \(P_4\) has positive definite primitive image \(U_4\)
of dimension \(\binom n4e_4\), contained in \(\mathcal R_n\).
Consequently
\begin{equation}\label{mo:eq-cubic-split}
 \mathcal R_n=U_4\perp\mathcal R'_n,\qquad
 \nu(Y)=n\nu(X)+n_-(\mathcal R'_n),\qquad
 \mathcal R'_n=\mathcal R_n\cap\ker P_4.
\end{equation}
The idempotent identities are numerical identities; no
Chow-idempotence assertion is needed.
\end{theorem}
\begin{proof}
Pushforward by \(F_I\) raises codimension by twelve and four
copies of \(S\) lower it by twelve. The symmetry of \(S\)
makes \(P_I\) self-adjoint. The cohomology of \(\Gamma_IZ\),
for any actual middle cycle \(Z\), is pure of type \(1111\).
For an actual \(z\) of this type, projection formula gives
\[
 \Gamma_IF_I^*z\equiv a_nz,\qquad
 \Gamma_IF_J^*z\equiv0\quad(I\ne J)
\]
modulo homological equivalence. The coefficient follows by
requiring degree seven on each retained coordinate; cross terms
integrate an unmatched odd coordinate. Applying the basepoint
projector to \(\Gamma_IZ\) changes it only homologically.
Its numerical image is therefore in \(E_4\), and the displayed
identities prove the image and projector assertions.

Every divisor on \(Y\) comes from \(X^n\), and has odd degree
on at most two factors. Thus a four-active class pairs to zero
with \(HD\) for every divisor \(D\). It is also orthogonal to
\(\mathcal E_n\) and \(H\mathcal M_n\) by the same parity
argument. It lies in the complete residual; self-adjointness and
positivity now give \eqref{mo:eq-cubic-split}.
\end{proof}

\subsection{The complete residual bound}

Write \(\beta_j=\dim H^j(X,\mathbb Q_\ell)\), and set
\[
 B_{\le3}(n)=n\beta_4+n(n-1)\beta_3\beta_1
   +\binom n2\beta_2^2+3\binom n3\beta_2\beta_1^2.
\]

\begin{theorem}\label{mo:cubic-bound}
Assume \(\mathrm{AVH}\) and that the actual cycle classes on \(Y\) are ambient as in
\eqref{mo:eq-ambient}. Then
\begin{align}
 \dim\mathcal R'_n
  &\le B_{\le3}(n)-ns_X-\binom n2\rho^2-m_n,
       \label{mo:eq-cubic-dimension}\\
 n\nu(X)\le\nu(Y)
  &\le n\nu(X)+B_{\le3}(n)-ns_X-\binom n2\rho^2-m_n.
       \label{mo:eq-cubic-index}
\end{align}
These bounds hold for every selected section. They are uniform
in \(b\) and have degree at most three in \(n\).
The full middle space also satisfies
\[
 \dim N^2(Y)\le B_{\le3}(n)+\binom n4 e_4.
\]
\end{theorem}
\begin{proof}
Let \(V_4\subset H^4(X^n)\) be the sum of the four-degree-one
K\"unneth subspaces, and \(V_{\le3}\) the complementary sum.
The projector computation gives
\(P_4i^*\alpha=i^*(\alpha_{V_4})\).
For a numerical element of \(\ker P_4\), replace its actual
representative \(Z\) by \((1-P_4)_*Z\). This has the same numerical
class and cohomology in \(i^*V_{\le3}\). The replacement is
essential: numerical vanishing alone is not cohomological
vanishing.

Choose a basis of the nondegenerate numerical space
\(\ker P_4\) with such representatives. Their cohomology classes
are \(\mathbb Q_\ell\)-independent: pairing a relation with the
same representatives gives the kernel of a nonsingular rational
Gram matrix. Thus
\(\dim\ker P_4\le\dim V_{\le3}=B_{\le3}(n)\).
The patterns \(4,31,22,211\) give the four terms.
Subtract the dimensions of \(\mathcal E_n\) and
\(H\mathcal M_n\), then apply \eqref{mo:eq-cubic-split}.
\end{proof}

Over a finite field, a sharper replacement for \(B_{\le3}(n)\) is
\[
 \dim T_{\le3},\qquad
 T_{\le3}=\bigcup_{a\geq1}\ker(F^a-1)
              \ \subset V_{\le3}(2).
\]
This is the finite-orbit part of the full twisted K\"unneth
blocks of types \(4,31,22,211\), rather than the separate
invariant dimensions of individual \(H^j(X)\).
The union equals \(\ker(F^a-1)\) for a sufficiently divisible
\(a\). Generalized root-of-unity multiplicities give a possibly
larger bound without semisimplicity. No Tate surjectivity is used.

\subsection{Exact recovery with divisorial \texorpdfstring{$H^2$}{H2}}

\begin{theorem}\label{mo:zero-residual}
Suppose \eqref{mo:eq-ambient} holds and
\[
 H^1(X,\mathbb Q_\ell)=0,\qquad
 H^2(X,\mathbb Q_\ell(1))
   =\langle\text{divisor classes}\rangle_{\mathbb Q_\ell}.
\]
Then
\[
 N^2(Y)=\mathcal E_n,\quad \mathcal R_n=0,\quad
 \dim N^2(Y)=ns_X+\binom n2\rho^2,\quad \nu(Y)=n\nu(X).
\]
This statement uses neither \(\mathrm{AVH}\) nor algebraicity of
\(H^4(X)\), and assumes no middle-dimensional
numerical--homological comparison.
\end{theorem}
\begin{proof}
Choose a numerical divisor basis \(D_a\), put \(l_a=hD_a\),
and set \(G_{ab}=\deg_Xh^2D_aD_b\). The divisor index theorem
makes \(G\) nonsingular. The actual correspondence
\[
 \pi_X=\Delta_X-\sum_{a,b}(G^{-1})_{ab}l_a\times l_b
\]
acts on \(H^4(X)\) as projection onto its complete primitive
space \(P^4(X)\): \(hH^2(X)\) is exactly the span of the \(l_a\),
whose orthogonal is \(\ker(h:H^4\to H^6)\).

K\"unneth gives
\[
 H^4(X^n)=\bigoplus_i p_i^*P^4(X)\oplus\mathcal L_{n,\ell},
\]
where \(\mathcal L_{n,\ell}\) is generated by the actual cycles
\(h_iD_{a,i}\) and \(D_{a,i}D_{b,j}\).
Proposition~\ref{mo:external} makes their numerical span on \(Y\)
nondegenerate of dimension \(n\rho+\binom n2\rho^2\).
These cycles give a rational cohomological basis as well.

For primitive \(\alpha_j\in H^4(X)\), projection formula and
multinomial expansion give
\[
 \pi_Xf_{i*}f_j^*\alpha_j=e\delta_{ij}\alpha_j,\qquad
 \pi_Xf_{i*}\mathcal L_{n,\ell}=0.
\]
A cross term is a multiple of
\(\int_X\alpha_jh^2=0\); pushforwards of the
\(\mathcal L\)-generators lie in \(hH^2(X)\).
For an actual \(Z\in\mathrm{CH}^2(Y)_{\mathbb Q}\), the actual
cycle \(u_i=e^{-1}(\pi_X)_*f_{i*}Z\) therefore represents its
\(i\)-th primitive component.
The remainder \(Z_0=Z-\sum_i f_i^*u_i\) has cohomology in
\(\mathcal L_{n,\ell}\). Choose its rational numerical basis
\(l_1,\ldots,l_t\) and Gram matrix \(K\). Its coefficients are
\[
 c_a=\sum_b(K^{-1})_{ab}\deg_Y(Z_0l_b)\in\mathbb Q.
\]
Nondegeneracy gives
\(\operatorname{cl}(Z_0)=\sum_ac_a\operatorname{cl}(l_a)\).
Hence every middle numerical class belongs to \(\mathcal E_n\).
There are no mixed numerical divisors because \(H^1(X)=0\).
The conclusion follows from Proposition~\ref{mo:external}.
\end{proof}

\begin{corollary}\label{mo:ci-fourfold}
For every smooth projective four-dimensional complete
intersection \(X/\overline{\mathbb F}_p\) in projective space,
selected sections satisfy
\[
 \dim N^2(Y)=ns_X+\binom n2,\qquad
 \dim P_H^2(Y)=n(s_X-1)+\binom n2,\qquad
 \nu(Y)=n\nu(X).
\]
\end{corollary}
\begin{proof}
Weak Lefschetz gives \(H^1(X)=0\), \(H^2(X)=\mathbb Q_\ell h\),
and \(\rho=1\). Apply Theorems~\ref{mo:selector} and
\ref{mo:zero-residual}.
\end{proof}

This equality retains the sign of the original primitive form.
The cubic bound likewise allows \(\nu(X)>0\); neither assertion
supplies a sublinear total-index estimate.

%% file: sections/nonabelian-models.tex
\section{Complete algebraic models for curve--threefold products}
\label{mo:sec-nonabelian}

Let \(B/\overline{\mathbb F}_p\) be a smooth complete-intersection
threefold with hyperplane class \(h_B\), and suppose that every
Frobenius root \(\xi\) on \(H^3(B)\) has \(\xi/q\) nonintegral.
This condition is independent of a finite extension of the
definition field. Put \(v_B=\deg_Bh_B^3\).
Let \(C/\overline{\mathbb F}_p\) be a smooth connected curve of
genus \(g\), and let \(h_C\) be very ample of degree \(a>0\).
We use
\[
 X=C\times B,\quad h_X=h_C+h_B,\quad
 M=X^n,\quad D=4n,\quad d=D-4,\quad H=\sum_i h_{X_i},
\]
and the comparison variety
\[
 W=C^n\times(\mathbb P^3)^n,\qquad
 H_0=\sum_i h_{C_i}+\sum_i u_i.
\]

\begin{theorem}\label{mo:complete-model}
For every positive \(n\) with \(4\mid n\) and every sufficiently large even \(b\),
let \(i:Y\hookrightarrow M\) be a selected section.
There are actual rational correspondences inducing isomorphisms
\[
 N^2(W)\xrightarrow{\ \sim\ }N^2(M)
                \xrightarrow{\ i^*\ }N^2(Y).
\]
They identify all numerical divisor tests and the complete
primitive subspaces, and multiply the polarized codimension-two
pairing \(\deg_W(zwH_0^{D-4})\) by exactly \(b^dv_B^n\).
On \(W\) and \(M\), primitivity means vanishing against
\(H_0^{D-3}E\) and \(H^{D-3}E\), respectively, for every
numerical divisor \(E\).
Using \(\mathrm{AVH}\), the primitive form on \(Y\) is positive
definite for every ample polarization. Using also
\(\mathrm{AVD}_\ell\), numerical and \(\ell\)-adic homological
equivalence coincide in codimension two on \(W,M,Y\).
For the numerical sign, no abelian Hodge input is needed when
\(g=0\); when \(g=1\), Ancona's abelian-fourfold theorem suffices.
\end{theorem}

\subsection{An actual Tate retraction in codimension two}

Weak Lefschetz and duality identify all even cohomology of \(B\)
with its hyperplane powers; its only remaining cohomology is
\(H^3(B)\). The actual projectors
\[
 \pi_{2j}^B=v_B^{-1}h_B^{3-j}\boxtimes h_B^j
 \quad(0\le j\le3),\qquad \pi_T^B=\sum_j\pi_{2j}^B
\]
are mutually orthogonal. Define
\[
 \Gamma=\sum_{j=0}^3u^{3-j}\boxtimes h_B^j,\qquad
 \Psi=v_B^{-1}\sum_{j=0}^3h_B^{3-j}\boxtimes u^j.
\]
Composition of these product cycles gives
\(\Psi\Gamma=1\), \(\Gamma\Psi=\pi_T^B\).
Set \(\Phi=1_{C^n}\times\Gamma^{\otimes n}\) and
\(\Psi_n=1_{C^n}\times\Psi^{\otimes n}\).
The projective-bundle formula shows that \(\Phi\) acts by the
ring substitution \(u_i\mapsto h_{B_i}\), carrying \(H_0\) to \(H\).

Any degree-four component involving an \(H^3(B_j)\) has the form
\(H^1(C_i)\otimes H^3(B_j)\). Actual curve projectors, the
preceding \(B\)-projectors, and degree-zero projectors on unused
factors extract it from an actual mixed cycle on \(C_i\times B_j\).
Such a cycle induces a Frobenius-equivariant map
\[
 H^1(C_i)\longrightarrow H^3(B_j)(1).
\]
After an extension defining the cycle, the source roots are
algebraic integers and the target roots are nonintegral.
Their characteristic polynomials are coprime, so the map is
zero, without semisimplicity. Therefore
\[
 \operatorname{cl}(\Phi\Psi_n z)=\operatorname{cl}(z)
 \quad\text{for every }z\in\mathrm{CH}^2(M)_{\mathbb Q}.
\]
It follows that \(\Phi,\Psi_n\) are inverse on the entire
\(N^2\). They likewise identify \(N^1(W)\) with \(N^1(M)\).
Substitution and integration give
\begin{align}
 \deg_M(\Phi z\,\Phi w\,H^{D-4})
   &=v_B^n\deg_W(zwH_0^{D-4}),\label{mo:eq-tate-pairing}\\
 \deg_M(\Phi z\,H^{D-3}\Phi E)
   &=v_B^n\deg_W(zH_0^{D-3}E)\quad(E\in N^1(W)).
       \label{mo:eq-tate-tests}
\end{align}
These are actual numerical identifications; no
numerical-to-cohomological cycle map has been presumed.

\subsection{All parity blocks and all divisor tests}

Use the three Chow projectors of each curve and the
projective-bundle decomposition of the projective factors.
Degree four has zero, two, or four curve coordinates of odd
degree. These actual projections exhaust numerical classes,
and distinct odd supports are orthogonal for
\(Q_0(z,w)=\deg_W(zwH_0^{D-4})\).
The divisor space is similarly the sum of its even and
two-odd-coordinate parts.

For four odd factors, a class comes from an actual \(\alpha\)
on the four active curves, pure of type \(1111\).
The argument of Lemma~\ref{mo:four-sign} gives positivity and,
using \(\mathrm{AVD}_\ell\), nondegeneracy on rational algebraic
cohomology. Its coefficient is
\begin{equation}\label{mo:eq-model-four}
 Q_0(\alpha,\alpha)=
 a^{n-4}\frac{(D-4)!}{(3!)^n}\deg_{C^4}(\alpha^2).
\end{equation}
It is fully primitive: the remaining factors have total
dimension \(D-4\), so \(H_0^{D-3}\alpha=0\) in cohomology.
This is the only block requiring \(\mathrm{AVH}\).
For \(g=1\), it lies on the abelian fourfold \(C^4\), so
\cite[Theorems 1.3--1.4]{moAncona} gives the numerical sign.
That replacement alone does not assert \(\mathrm{AVD}_\ell\)
for every \(\ell\).

For two odd factors \(i,j\), let
\[
 A_{ij}=M^1(C_i,C_j)
   \simeq\operatorname{Hom}(J(C_i),J(C_j))_{\mathbb Q}.
\]
Its divisor intersection form \(Q_{ij}\) is negative definite.
List the unused Tate generators \(L_s\): \(h_{C_s}\) on the
unused curves, of capacity \(m_s=1\), and \(u_s\) on the
projective spaces, of capacity \(m_s=3\). Their total capacity
is \(M_0=D-2\). Every middle class in the block is uniquely
\(z=\sum_s\alpha_sL_s\), with \(\alpha_s\in A_{ij}\).
Set \(K=(M_0-2)!a^{n-2}/\prod_s m_s!>0\).
Multinomial expansion gives
\begin{equation}\label{mo:eq-two-odd}
 Q_0(z,z)=K\left[
 Q_{ij}\left(\sum_sm_s\alpha_s,\sum_sm_s\alpha_s\right)
       -\sum_sm_sQ_{ij}(\alpha_s,\alpha_s)\right].
\end{equation}
The coefficient is \(m_sm_t\) for distinct indices, and
\(m_s(m_s-1)\) on the diagonal.
Testing against every mixed divisor on the same active pair,
and using nondegeneracy of \(Q_{ij}\), makes the complete
primitive condition exactly
\[
 \sum_sm_s\alpha_s=0.
\]
On this kernel \eqref{mo:eq-two-odd} is strictly positive.
The full coefficient matrix
\(mm^{\mathsf t}-\operatorname{diag}(m_s)\) has determinant
\[
 (-1)^k\left(\prod_s m_s\right)(1-M_0)\ne0.
\]
Together with the classical divisor comparison on \(C_i\times C_j\),
this also proves full nondegeneracy on algebraic cohomology.

For no odd factors, the algebra is the explicit truncated ring
\[
 R=\mathbb Q[L_1,\ldots,L_k]/(L_s^{m_s+1}),\qquad
 \sum_sm_s=D,\qquad \int\prod_sL_s^{m_s}=a^n>0,
\]
with capacities \(1\) and \(3\). Write \(L=\sum_sL_s\) and
\(\Lambda=\sum_s\Lambda_s\), where
\(\Lambda_sL_s^j=j(m_s-j+1)L_s^{j-1}\).
The elementary tensor-product \(\mathfrak{sl}_2\) decomposition gives
\[
 \ker(L^{D-3}:R^2\to R^{D-1})=\ker(\Lambda:R^2\to R^1)
\]
and an isomorphism \(L^{D-4}:R^2\to R^{D-2}\).
Here is also an explicit sign check. Set
\(w=\exp(L)\exp(-\Lambda)\exp(L)\) and
\(K_0|_{R^r}=(-1)^r\).
All exponentials are finite sums, and on monomials
\[
 wK_0(L^{\boldsymbol j})=
 \prod_s\frac{j_s!}{(m_s-j_s)!}L^{\boldsymbol m-\boldsymbol j}.
\]
Thus \(\langle x,y\rangle=\int xwK_0y\) is diagonal positive.
For \(x\in R^2\cap\ker\Lambda\), its string has length \(D-4\),
so \(wx=L^{D-4}x/(D-4)!\). Consequently
\[
 \int x^2L^{D-4}=(D-4)!\langle x,x\rangle>0
 \quad(x\ne0).
\]
The full form is nondegenerate by monomial duality and
the displayed Lefschetz isomorphism.

These three blocks prove positivity on the complete numerical
primitive space of \(W\). They also prove nondegeneracy on its
rational algebraic degree-four cohomology, using
\(\mathrm{AVD}_\ell\) only in the four-odd block.
A numerically zero actual cycle pairs to zero with every
actual \(wH_0^{D-4}\), and therefore has zero cohomology.
This proves \(D^2_\ell(W)\).
The retraction and \eqref{mo:eq-tate-pairing}--\eqref{mo:eq-tate-tests}
give \(D^2_\ell(M)\) and the full numerical sign on \(M\).

\subsection{An actual inverse on the whole ambient cohomology}

On \(B\) define the lowering correspondence
\[
 \Lambda_B=v_B^{-1}\sum_{j=1}^3
       j(4-j)h_B^{3-j}\boxtimes h_B^{j-1}.
\]
It sends \(h_B^j\) to \(j(4-j)h_B^{j-1}\) and kills \(H^3(B)\).
Multiplication by \(h_B\) also kills \(H^3(B)\), since
\(H^5(B)=0\). On \(C\), put
\(\Lambda_C=a^{-1}[C\times C]\); it sends \(h_C\) to \(1\)
and kills \(H^1(C)\). The sums of these operators on all
factors, with identity correspondences elsewhere, give actual
operators \(L=\cup H,\Lambda\) satisfying the
\(\mathfrak{sl}_2\) relations on all cohomology of \(M\),
including its odd nonalgebraic summands.

On \(L^jP^{4-2j}(M)\subset H^4(M)\), \(j=0,1,2\), the
operator \(F=\Lambda^dL^d\) acts by
\[
 c_j=\left(\frac{(d+j)!}{j!}\right)^2.
\]
Indeed the primitive string has length \(d+2j\), and lowering
\(L^{d+j}\) by \(d\) gives the displayed product.
For \(d>0\) these values are distinct. Rational interpolation
produces \(p\in\mathbb Q[T]\) with \(p(c_j)=c_j^{-1}\).
Thus the actual correspondence
\[
 S_M=p(F)\Lambda^d\in\mathrm{CH}^4(M\times M)_{\mathbb Q}
\]
inverts \(L^d:H^4(M)\to H^{2D-4}(M)\).
For \(d=0\), take \(p=1\).
All denominators belong to rational cycle coefficients, so no
ground-field characteristic is excluded.

\subsection{Recovery on the selected fourfold}

For an actual middle cycle \(Z\) on \(Y\), selectedness gives
\(\operatorname{cl}(Z)=i^*\alpha\). Define
\[
 T_Y=b^{-d}S_Mi_*:\mathrm{CH}^2(Y)_{\mathbb Q}
                       \longrightarrow\mathrm{CH}^2(M)_{\mathbb Q}.
\]
Then
\(\operatorname{cl}(T_YZ)=b^{-d}S_M(b^dL^d\alpha)=\alpha\).
Both \(i^*T_Y-1\) and \(T_Yi^*-1\) annihilate actual cycle
classes. Hence \(i^*:N^2(M)\to N^2(Y)\) is an isomorphism
with the indicated actual inverse. This recovers algebraic
preimages, rather than only cohomological ones.

Every divisor on \(Y\) comes from \(M\), so
\[
 \deg_Y(i^*u\,H_Y\,i^*E)
       =b^d\deg_M(uH^{D-3}E)
\]
identifies the complete primitive tests. Combining this with
\eqref{mo:eq-tate-pairing} gives
\begin{equation}\label{mo:eq-full-model}
 Q_Y(i^*\Phi z,i^*\Phi w)=
       b^dv_B^n Q_0(z,w).
\end{equation}
This proves the numerical assertion of
Theorem~\ref{mo:complete-model}. Its sign for any other ample
polarization follows from
\(\nu(Y)=n_-(N^2(Y))-(\rho(Y)-1)\).
Finally, if \(Z\) is numerically zero, then \(T_YZ\) is
numerically zero on \(M\); \(D^2_\ell(M)\) and the recovery
identity give \(\operatorname{cl}(Z)=0\).
This completes the proof.

\subsection{A nonzero class in the complete residual}

\begin{proposition}\label{mo:nonzero-residual}
If \(g\ge1\), the complete residual \(\mathcal R_n\) of every
selected section in Theorem~\ref{mo:complete-model} is nonzero.
It contains an explicit actual class of square
\[
 4g^2 b^{4n-4}v_B^n a^{n-4}
       \frac{(4n-4)!}{6^n}>0.
\]
\end{proposition}
\begin{proof}
Fix a point class \(t\) on \(C\), and write
\(D_{ij}=\Delta_{ij}-t_i-t_j\).
Its surface self-intersection is \(-2g\).
The actual class \(\alpha=D_{12}D_{34}\) on the first four
curve factors therefore has square \(4g^2\).
Pull it to \(M\) and restrict to \(Y\).
It has four odd curve factors and is fully primitive.
The complete external space has all-even curve parity,
since \(N^2(C\times B)=\mathbb Qh_B^2\oplus\mathbb Qth_B\);
the space \(H\mathcal M_n\) has two-odd parity.
Thus \(\alpha|_Y\in\mathcal R_n\).
Equations \eqref{mo:eq-model-four} and \eqref{mo:eq-full-model}
give the stated square.
\end{proof}

For \(g\ge2\) and a complete-intersection type satisfying
\(\sum d_i>r+4\), both \(K_B\) and \(K_C\) are ample.
Hence \(K_X\) is ample, and adjunction makes \(K_Y\) ample.
The original fourfold \(X=C\times B\) is nonabelian: its
Albanese image has dimension at most one.
No conclusion about uniruledness is inferred merely from
canonical ampleness in positive characteristic.

%% file: sections/iterated-models.tex
\section{Transfer from coordinate nef intersections and finite iteration}
\label{mo:sec-towers}

The complete models of the preceding section use a concrete
curve--Tate decomposition.  A second construction replaces that
decomposition by an abelian ambient variety and an invertible
intersection operator.  Its fundamental class is generally a mixed
product of nef divisors.  We first give the transfer statement needed
for this situation and then verify its hypotheses at every stage of an
arbitrary finite iteration of the selected power-section construction.
The abelian Hodge input \(\mathrm{AVH}\) is used on the entire numerical
cycle algebra, in all codimensions.  The comparison input
\(\mathrm{AVD}_{\ell}\) is used only for the conclusions about
homological equivalence.

\subsection{An actual inverse for a specified intersection operator}

\begin{lemma}\label{mo:specified-inverse}
Let \(A\) be an abelian variety of dimension \(D\), let
\(0\leq k\leq D\), and let
\(C\in CH^{D-k}(A)_{\mathbb Q}\).  Suppose that multiplication by its
class is an isomorphism
\[
 C:H^k(A,\mathbb Q_\ell)\longrightarrow
 H^{2D-k}(A,\mathbb Q_\ell(D-k)).
\]
Its inverse on these degrees is induced by an actual rational
correspondence
\(\Psi_C\in CH^k(A\times A)_{\mathbb Q}\).  The correspondence can be
chosen to act as zero on the other cohomological degrees.
\end{lemma}

\begin{proof}
Use the classical algebraic K\"unneth projectors of an abelian variety
and an algebraic inverse \(\Lambda_{A,k}\) for a fixed ample Lefschetz
operator \(L^{D-k}\); see
\cite[Theorem 4-1 and Proposition 4-3]{moKleiman}.
Let \(\pi_k\) and \(\pi_{2D-k}\) denote the required projectors and put
\[
 F=\pi_k\Lambda_{A,k}C\pi_k.
\]
This is an actual correspondence of degree zero, invertible on
\(H^k(A)\) and zero on the remaining degrees.  The correspondence trace
formula gives, for \(r\geq1\),
\[
 \operatorname{Tr}(F^r\mid H^k(A))
   =(-1)^k\deg\bigl(F^r\cdot\Delta_A\bigr)\in\mathbb Q.
\]
Newton identities show that its characteristic polynomial on \(H^k\)
has rational coefficients:
\[
 P(T)=T^s+a_1T^{s-1}+\cdots+a_s,\qquad a_s\neq0.
\]
On this summand the actual rational polynomial
\[
 G=-a_s^{-1}
  \bigl(F^{s-1}+a_1F^{s-2}+\cdots+a_{s-1}\pi_k\bigr)
\]
is the inverse of \(F\), by Cayley--Hamilton.  All terms are cut by
\(\pi_k\), and a constant term is evaluated on \(\pi_k\), including when
\(s=1\).  Therefore
\[
 \Psi_C=G\Lambda_{A,k}\pi_{2D-k}
\]
has the asserted action and codimension \(k\).  The construction requires
only the stated cohomological actions of the projectors, not
idempotence modulo rational equivalence.
\end{proof}

When \(k=4\), the two inverse identities applied to actual cycles give
inverse maps
\[
 C:N^2(A)\ \xrightarrow{\ \sim\ }\ N^{D-2}(A).
\]
Indeed, homologically trivial actual cycles are numerically trivial.
Consequently the form \(\deg_A(uvC)\) on \(N^2(A)\) is nondegenerate by
numerical duality.  This conclusion precedes any assertion about its
sign.

\subsection{A mixed numerical form at the boundary of a coordinate cone}

Let
\[
 A=\prod_{j=1}^t A_j,\qquad D=\dim A\geq4,
\]
where every factor has positive dimension, and fix ample rational
classes \(h_j\) on the factors.  We use the same notation for their
pullbacks to \(A\).  Define
\[
 \mathcal K=\left\{\sum_j t_jh_j:t_j>0\right\},\qquad
 \overline{\mathcal K}=
 \left\{\sum_j t_jh_j:t_j\geq0\right\}.
\]
The elements of \(\mathcal K\) are ample and those of
\(\overline{\mathcal K}\) are nef.

\begin{lemma}\label{mo:coordinate-cone}
Assume \(\mathrm{AVH}\).  If \(H,\eta_1,\ldots,\eta_{D-4}\) lie in
\(\mathcal K\), then
\[
 q_{\boldsymbol\eta}(u,v)
   =\deg_A(uv\eta_1\cdots\eta_{D-4})
\]
is positive definite on
\[
 \ker\!\left(
 H\eta_1\cdots\eta_{D-4}:
 N^2(A)_{\mathbb R}\longrightarrow N^{D-1}(A)_{\mathbb R}
 \right).
\]
\end{lemma}

\begin{proof}
We verify the real polarizing cone required by Cattani's abstract
mixed Hodge--Riemann theorem \cite{moCattani}.  On a factor \(A_j\),
interpolation in multiplication by an integer \(a\geq2\) gives actual
cohomological projectors
\[
 \pi_{j,k}
   =\prod_{\substack{0\leq l\leq2\dim A_j\\l\neq k}}
       \frac{[a]^*-a^l}{a^k-a^l}.
\]
Their products give a multidegree decomposition on the full numerical
ring \(N^*(A)\).  Products of projected actual classes have the sum of
their multidegrees: the cohomological identity implies the numerical
identity.  Thus for positive real \(t_j\) the operation
\[
 S_{\boldsymbol t}
   =\sum_{\boldsymbol k}
        \left(\prod_jt_j^{k_j/2}\right)\pi_{\boldsymbol k}
\]
is a real algebra automorphism of \(N^*(A)_{\mathbb R}\), with inverse
\(S_{\boldsymbol t^{-1}}\).  If \(H_0=\sum_jh_j\), then
\[
 S_{\boldsymbol t}(H_0)=\sum_jt_jh_j,\qquad
 \deg_A S_{\boldsymbol t}(w)
    =\left(\prod_jt_j^{\dim A_j}\right)\deg_Aw
       \quad(w\in N^D(A)_{\mathbb R}).
\]
This positive top-degree scale transports both numerical hard
Lefschetz and the ordinary abelian Hodge signs from \(H_0\) to every
real member of \(\mathcal K\).

For completeness, the graded vector space in Cattani's
Definition~2.3 is
\[
 V_{D-2r}=N^r(A)_{\mathbb R},\qquad
 V^{D-r,D-r}=N^r(A)_{\mathbb C}.
\]
On complementary codimensions set
\[
 S(u,v)=(-1)^r\deg_A(uv)\qquad(u\in N^r(A)),
\]
and set \(S=0\) on the other pairs.  The form has parity \((-1)^D\).
Divisor multiplication has type \((-1,-1)\) and is infinitesimally
skew for \(S\).  Take the abelian subspace of operators in
Cattani's definition to be
\(\mathfrak a=\operatorname{span}_{\mathbb R}\{L_{h_j}\}
\subset\mathfrak o_{-2}(V,S)\).
On a primitive subspace its polarization condition is
exactly the numerical sign
\((-1)^r\deg_A(u^2H^{D-2r})>0\).
Abelian Lefschetz and \(\mathrm{AVH}\) therefore give a polarized
Hodge--Lefschetz module.  The convex cone \(\mathcal K\) consists of
Lefschetz elements and contains \(H_0\), so it lies in its polarizing
cone.  Cattani's Theorems~4.2--4.4 give the asserted mixed relation.
This is an application to a real numerical algebra; no lift of \(A\)
or of a subvariety to characteristic zero is required.
\end{proof}

\begin{theorem}[Coordinate-nef transfer]\label{mo:nef-transfer}
Assume \(\mathrm{AVH}\).  Let \(J:Y\hookrightarrow A\) be a closed
immersion of a smooth projective integral fourfold, and let
\(H\in\mathcal K_{\mathbb Q}\).  Suppose that
\[
 [Y]=\gamma=c\lambda_1\cdots\lambda_{D-4}
 \quad\hbox{in cohomology},\qquad
 c\in\mathbb Q_{>0},\quad
 \lambda_a\in\overline{\mathcal K}_{\mathbb Q},
\]
that
\[
 \gamma:H^4(A)\longrightarrow H^{2D-4}(A)(D-4)
 \quad\hbox{is an isomorphism},
\]
and that the cohomology class of every actual codimension-two cycle on
\(Y\) belongs to \(J^*H^4(A)\).  Then
\begin{equation}\label{mo:eq-nef-recovery}
 J^*:N^2(A)\xrightarrow{\ \sim\ }N^2(Y),\qquad
 (J^*)^{-1}=\Psi_\gamma J_*,
\end{equation}
where \(\Psi_\gamma\) is an actual correspondence as in
Lemma~\ref{mo:specified-inverse}.  Moreover \(J^*:N^1(A)\to N^1(Y)\)
is an isomorphism, and
\begin{equation}\label{mo:eq-nef-form}
 Q_Y(J^*u,J^*v)=\deg_A(uv\gamma),\qquad
 P^2_{J^*H}(Y)\cong
 \ker\bigl(\gamma H:N^2(A)\to N^{D-1}(A)\bigr).
\end{equation}
The displayed primitive form is positive definite.  Hence
\(\nu(Y)=0\) for every ample rational polarization.  If
\(\mathrm{AVD}_{\ell}\) is also assumed, numerical and
\(\ell\)-adic homological equivalence coincide on \(CH^2(Y)_{\mathbb Q}\).
\end{theorem}

\begin{proof}
Put \(T=\Psi_\gamma J_*\).  For an actual cycle \(Z\) write
\(\operatorname{cl}(Z)=J^*\alpha\).  Projection formula gives
\[
 \operatorname{cl}(TZ)=\Psi_\gamma\gamma\alpha=\alpha,
 \qquad
 \operatorname{cl}(J^*TZ-Z)=0.
\]
Conversely \(TJ^*u-u\) is homologically zero for every actual
codimension-two cycle \(u\) on \(A\).  Correspondences preserve numerical
equivalence, so these two identities prove the complete numerical
isomorphism.  Projection formula gives the pairing in
\eqref{mo:eq-nef-form}.  Lemma~\ref{mo:specified-inverse} and numerical
duality make
\[
 V=N^2(A)_{\mathbb R},\qquad q_0(u,v)=\deg_A(uv\gamma)
\]
a nondegenerate quadratic space.

Restriction is injective on numerical divisors.  Indeed,
\(J^*D=0\) implies \(J^*(HD)=0\); the middle inverse gives \(HD=0\),
and abelian numerical hard Lefschetz gives \(D=0\).
On \(W=HN^1(A)_{\mathbb R}\) the form is
\[
 q_0(HD,HE)=\deg_Y\bigl((J^*H)^2J^*D\,J^*E\bigr).
\]
The full divisor form on \(Y\) is Lorentzian.  The restricted divisor
space contains the positive vector \(J^*H\), so its restricted form is
nondegenerate of signature \((1,\rho(A)-1)\).

For \(\epsilon>0\), put
\[
 \gamma_\epsilon=c\prod_a(\lambda_a+\epsilon H),\qquad
 q_\epsilon(u,v)=\deg_A(uv\gamma_\epsilon).
\]
Every perturbed factor belongs to \(\mathcal K\).  Lemma
\ref{mo:coordinate-cone} gives positivity on
\(W^{\perp,q_\epsilon}\), which is exactly its mixed primitive
kernel by numerical duality.  Choose a basis \(w_1,\ldots,w_t\) of \(W\)
and let \(G_\epsilon=(q_\epsilon(w_a,w_b))\).  Since \(G_0\) is
invertible, \(G_\epsilon\) is invertible for small positive
\(\epsilon\).  For \(u\in W^{\perp,q_0}\), define
\begin{equation}\label{mo:eq-nef-correction}
 {\boldsymbol b}_\epsilon=(q_\epsilon(u,w_a))_a,\qquad
 u_\epsilon=u-\sum_a
       (G_\epsilon^{-1}{\boldsymbol b}_\epsilon)_a w_a.
\end{equation}
Then \(u_\epsilon\in W^{\perp,q_\epsilon}\) and \(u_\epsilon\to u\).
Consequently \(q_0(u,u)\geq0\).  Both \(V\) and \(W\) are
nondegenerate, so their orthogonal complement is nondegenerate.
Its semidefinite form is therefore positive definite.

This already proves positivity for every nonzero primitive class on
\(Y\): its inverse under \(J^*\) is nonzero and orthogonal to \(W\),
since all restricted divisors are available as tests.  Divisor
surjectivity follows next.  The full middle form on \(Y\) has negative
index \(\rho(A)-1\), while its divisor Lefschetz subspace has negative
index \(\rho(Y)-1\).  Thus \(\rho(Y)\leq\rho(A)\); divisor injectivity
gives equality.  This proves surjectivity and the complete primitive
identification in \eqref{mo:eq-nef-form}.

For any other ample rational \(L\) on \(Y\), the divisor index theorem
gives the nondegenerate decomposition
\[
 N^2(Y)=LN^1(Y)\perp P_L^2(Y),\qquad
 n_-(P_L^2(Y))=n_-(Q_Y)-(\rho(Y)-1)=0.
\]
The primitive form is consequently positive definite for \(L\).
Finally, a numerically zero actual \(Z\) has \(TZ\) numerically zero on
\(A\); under \(\mathrm{AVD}_\ell\) its class is zero.  The
representative-level identity
\(\operatorname{cl}(Z)=J^*\operatorname{cl}(TZ)\) proves the
comparison on \(Y\).
\end{proof}

The primitive correction \eqref{mo:eq-nef-correction} is necessary:
a vector primitive for the limiting form need not be primitive for
the nearby forms.  Strictness also uses the separately proved
nondegeneracy of the full intersection operator and the divisor
subspace.  The theorem treats the specified coordinate nef cone; no
assertion about an arbitrary nef product is implicit.

\subsection{Abelian envelopes and closure under selected power sections}

Let \(A_0\) be an abelian fourfold over
\(\overline{\mathbb F}_p\), with a very ample integral class \(\theta\).
For \(A=A_0^m\), write
\[
 D=4m,\qquad H=\sum_{j=1}^m\theta_j.
\]
We shall say that a closed immersion \(j:Z\hookrightarrow A\) of a
smooth projective fourfold, equipped with \(h=j^*H\), is an
\emph{abelian envelope} if the following conditions hold:

\begin{enumerate}
\item Restriction \(H^k(A)\to H^k(Z)\) is an isomorphism for \(k<4\).
\item The actual fundamental class
 \(\Omega=j_*[Z]\) is a positive rational multiple of a product of
 \(D-4\) nonzero classes in the cone
 \(\{\sum_jt_j\theta_j:t_j\geq0\}\).
\item Multiplication by \(\Omega\) is an isomorphism from \(H^4(A)\)
 to \(H^{2D-4}(A)(D-4)\).
\item After descent to a finite field, the Frobenius-stable orthogonal
 complement
 \[
  V=\ker\bigl(j_*:H^4(Z)\to H^{2D-4}(A)(D-4)\bigr)
 \]
 has no root-of-unity Frobenius eigenvalue after twist by \(2\).
\end{enumerate}

These conditions are required for every coefficient prime
\(\ell\neq p\); the geometric construction below verifies them
simultaneously.  The invertibility condition gives
\(H^4(Z)=j^*H^4(A)\perp V\), with both summands nondegenerate.
Every actual middle cycle is ambient: its \(V(2)\)-component is fixed
by a power of Frobenius, whereas \(F^r-1\) is invertible there for every
\(r>0\).  Theorem~\ref{mo:nef-transfer} therefore applies.

\begin{proposition}\label{mo:envelope-closure}
If \(j:Z\hookrightarrow A_0^m\) is an abelian envelope, then every
selected admissible power section
\[
 i:Y\hookrightarrow Z^n,\qquad
 [Y]=b^dH_W^d,\quad H_W=\sum_i p_i^*h,\quad d=4n-4,
\]
provided by Theorem~\ref{mo:selector}, has an abelian envelope
\[
 J=(j^n)i:Y\hookrightarrow A^n=A_0^{mn}.
\]
\end{proposition}

\begin{proof}
Put \(W=Z^n\), \(B=A^n\), and \(H_B=\sum_i p_i^*H\).
The low-degree isomorphisms and K\"unneth formula give the complete
decomposition
\begin{equation}\label{mo:eq-power-envelope}
 H^4(W)=S\oplus\bigoplus_{i=1}^nV_i,\qquad
 S=(j^n)^*H^4(B),\quad V_i=p_i^*V.
\end{equation}
Every degree partition of \(4\) is present in \(S\).
An old complementary class already has degree four and can occur on
only one factor; two such classes would first have total degree eight.

Consider the hard-Lefschetz form
\[
 q_W(\alpha,\beta)=\int_W\alpha\beta H_W^d.
\]
The summands in \eqref{mo:eq-power-envelope} are orthogonal.
Indeed, a potentially nonzero marked-factor integral against \(S\)
has the form \(\int_Z v\,j^*\alpha\,h^a\), where
\(v\in V\) and the second factor has degree four.  It is zero because
\(j_*v=0\).  Terms of odd degree are zero separately.  For \(i\neq j\),
the pairing of \(V_i\) and \(V_j\) contains
\(\int_Zv h^2=0\) on a marked factor.  On each diagonal summand,
\begin{equation}\label{mo:eq-envelope-scalar}
 q_W|_{V_i}
  =e_0\,Q_Z|_V,\qquad
 e_0=\frac{d!}{(4!)^{n-1}}\bigl(\deg_Zh^4\bigr)^{n-1}>0.
\end{equation}
Thus \(\bigoplus_iV_i\) is nondegenerate.  Ordinary cohomological
hard Lefschetz makes \(q_W\) nondegenerate on all of \(H^4(W)\), so
its orthogonal complement \(S\) is nondegenerate as well.

Projection formula gives an equality of actual Chow classes
\begin{equation}\label{mo:eq-envelope-class}
 \Omega_Y=[Y]\text{ in }CH^{nD-4}(B)
   =b^dH_B^d\prod_{i=1}^np_i^*\Omega.
\end{equation}
The right side has \(n(D-4)+d=nD-4\) coordinate nef factors.
Its form on \(H^4(B)\) is \(b^dq_W|_S\), which is nondegenerate
by the preceding paragraph.  Poincar\'e duality proves the required
invertibility of multiplication by \(\Omega_Y\).

Weak Lefschetz gives \(H^k(W)\cong H^k(Y)\) for \(k<4\);
combined with the old envelope this gives \(H^k(B)\cong H^k(Y)\)
in the same range.  The selector gives an orthogonal decomposition
\[
 H^4(Y)=i^*H^4(W)\perp V_{\mathrm{new}}.
\]
Consequently the full decomposition relative to \(B\) is
\begin{equation}\label{mo:eq-envelope-new}
 H^4(Y)=J^*H^4(B)\perp
       \left(\mathop{\perp}_{i=1}^ni^*V_i\right)
       \perp V_{\mathrm{new}}.
\end{equation}
Each old \(V_i(2)\) has the required spectral exclusion, and so does
\(V_{\mathrm{new}}(2)\) by selection.  The exclusion survives a finite
field extension: if a positive power of an eigenvalue is a root of
unity, the eigenvalue was already one.  The complement in
\eqref{mo:eq-envelope-new} is exactly \(\ker J_*\), since its ambient
summand is nondegenerate.  This proves all envelope conditions.
\end{proof}

\begin{theorem}[Arbitrary finite depth]\label{mo:tower}
Assume \(\mathrm{AVH}\).  Start with \(X_0=A_0\) and \(h_0=\theta\).
For any finite sequence \(n_1,\ldots,n_r\) of positive integers
divisible by \(4\), choose at stage \(a\) a sufficiently large even
integer \(b_a\) and a selected admissible fourfold
\[
 X_a\subset X_{a-1}^{n_a},\qquad
 [X_a]=b_a^{d_a}H_a^{d_a},\qquad
 d_a=4n_a-4,\quad
 H_a=\sum_i p_i^*h_{a-1},\quad h_a=H_a|_{X_a}.
\]
Set
\[
 m_a=\prod_{s=1}^a n_s,\qquad A_a=A_0^{m_a},\qquad
 D_a=4m_a,\qquad L_a=\sum_{j=1}^{m_a}\theta_j.
\]
The composite closed immersion \(j_a:X_a\hookrightarrow A_a\)
is an abelian envelope, with \(h_a=j_a^*L_a\) and fundamental class
\begin{equation}\label{mo:eq-tower-class}
 \Omega_a=b_a^{d_a}L_a^{d_a}
                \prod_{i=1}^{n_a}p_i^*\Omega_{a-1},
 \qquad \Omega_0=1.
\end{equation}
Here \(p_i\) projects to a block of \(m_{a-1}\) leaf factors.
There are actual rational correspondences \(\Psi_a\) such that
\begin{equation}\label{mo:eq-tower-recovery}
 j_a^*:N^2(A_a)\xrightarrow{\ \sim\ }N^2(X_a),\qquad
 (j_a^*)^{-1}=\Psi_a(j_a)_*,
\end{equation}
and restriction is also an isomorphism on \(N^1\).  The complete
primitive space and form are
\begin{equation}\label{mo:eq-tower-primitive}
 P^2_{h_a}(X_a)\cong
 \ker\bigl(\Omega_aL_a:N^2(A_a)\to N^{D_a-1}(A_a)\bigr),
 \qquad
 Q_{X_a}(j_a^*u,j_a^*v)=\deg_{A_a}(uv\Omega_a).
\end{equation}
This form is positive definite on the displayed kernel, so
\(\nu(X_a)=0\) for every ample rational polarization.  In particular,
the complete residual \(\mathcal R_{n_a}\) of
\eqref{mo:eq-residual} is positive definite if it is nonzero.

If \(\mathrm{AVD}_\ell\) is assumed, numerical and
\(\ell\)-adic homological equivalence agree in every codimension
on \(X_a\).  The Lefschetz standard conjecture and algebraicity of
cohomological K\"unneth projectors also hold for each \(X_a\).
For \(a\geq1\),
\begin{equation}\label{mo:eq-tower-canonical}
 K_{X_a}=\kappa_a h_a,\qquad
 \kappa_a=\sum_{s=1}^a(4n_s-4)b_s>0,
\end{equation}
and \(X_a\) contains no rational curve.
\end{theorem}

\begin{proof}
The identity embedding \(A_0\hookrightarrow A_0\) is an envelope
with \(\Omega_0=1\) and complementary space zero.
Proposition~\ref{mo:envelope-closure} proves the envelope conditions
and \eqref{mo:eq-tower-class} inductively.  Theorem
\ref{mo:nef-transfer} gives the complete numerical recovery,
all divisor tests, and strict positivity.  The complete residual is
an orthogonal subspace of this positive primitive space, which proves
the stated residual conclusion without a vanishing assertion.

We give the additional standard-conjecture conclusions directly.
For these towers, algebraicity of Lefschetz inverses also follows
from the classical stability under products and hyperplane sections,
and algebraicity of K\"unneth projectors follows from the finite-field
theorem; see \cite[Proposition 4-3]{moKleiman}.
The following formulas give inverses compatible with the envelope.
For any envelope \(j:Z\hookrightarrow A\), write \(h=j^*H\).
For \(0\leq k<4\), multiplication by the actual class
\[
 C_k=\Omega H^{4-k}
\]
factors as
\begin{equation}\label{mo:eq-low-inverse}
 H^k(A)\xrightarrow[\sim]{j^*}H^k(Z)
 \xrightarrow[\sim]{h^{4-k}}H^{8-k}(Z)(4-k)
 \xrightarrow[\sim]{j_*}H^{2D-k}(A)(D-k).
\end{equation}
The last arrow is the Poincar\'e dual of the first; the middle
arrow is ordinary hard Lefschetz.  Lemma
\ref{mo:specified-inverse} gives an actual inverse \(\Psi_k\).
The correspondence
\[
 \Lambda_{Z,k}=j^*\Psi_kj_*
      \in CH^k(Z\times Z)_{\mathbb Q}
\]
inverts \(h^{4-k}\) on the specified cohomological degrees.
The retained source and target projectors make
\[
 \pi_k^Z=j^*\Psi_kj_*h^{4-k}
\]
act as identity on \(H^k(Z)\) and as zero on all other degrees.
Its transpose gives degree \(8-k\); subtracting these projectors
from the diagonal gives the degree-four projector.  These are
actual correspondences with the asserted cohomological actions.

This also proves the Lefschetz conclusion for any ample rational
polarization \(h'\) on \(Z\).  To see that an actual ambient lift of
its cohomology class is available, for a divisor \(D_Z\) define
\[
 R_1(D_Z)=\Psi_2j_*(h^2D_Z)\in CH^1(A)_{\mathbb Q}.
\]
Equation \eqref{mo:eq-low-inverse} gives
\(\operatorname{cl}(D_Z)=j^*\operatorname{cl}(R_1(D_Z))\).
Choose \(H'=R_1(h')\) and replace \(C_k\) by
\(\Omega(H')^{4-k}\).  The same factorization, now using hard
Lefschetz for \(h'\), proves its invertibility and yields the actual
inverse on \(Z\).  No ampleness of \(H'\) on \(A\) is needed for
Lemma~\ref{mo:specified-inverse}.

The comparison in codimension two was proved after
\eqref{mo:eq-nef-recovery}.  If an actual codimension-three cycle
\(z\) on \(Z\) is numerically zero, then \(j_*z\) is numerically
zero on \(A\), hence homologically zero by
\(\mathrm{AVD}_\ell\).  But
\[
 j_*:H^6(Z)\xrightarrow{\ \sim\ }H^{2D-2}(A)(D-4)
\]
is an isomorphism, dual to the restriction isomorphism in degree two.
Thus \(\operatorname{cl}(z)=0\).  For a numerically trivial divisor
\(z\), apply this conclusion to \(h^2z\) and then hard Lefschetz in
degree two.  Codimensions zero and four follow from connectedness
and the degree map.  The converse implication is always valid.
The strict middle sign, the ordinary divisor index theorem, and
these comparisons give the usual Hodge-type statement in every
relevant degree on the fourfold.

Finally, adjunction gives
\[
 K_{X_a}
  =\left(\sum_i p_i^*K_{X_{a-1}}+d_ab_aH_a\right)\bigm|_{X_a}
  =(\kappa_{a-1}+d_ab_a)h_a.
\]
This proves \eqref{mo:eq-tower-canonical}.  The absence of rational
curves follows from the closed immersion into an abelian variety:
an abelian variety admits no nonconstant morphism from
\(\mathbb P^1\).
\end{proof}

All depth quantifiers in Theorem~\ref{mo:tower} are finite.  The
threshold for \(b_a\) may depend on the preceding variety and on
\(n_a\).  At each stage the class \(\Omega_a\) is the actual mixed
product \eqref{mo:eq-tower-class}; it is not replaced by a single
ample power.  The all-codimension conclusions concern each
fourfold \(X_a\).  Products of old complementary classes can occur
in \(H^8\) and higher degrees of its powers, so the degree-four
argument does not make an all-codimension assertion for those
higher-dimensional varieties.

%% file: sections/cup-obstruction.tex
\section{A cup-product obstruction to smooth comparison}
\label{sec:cup-obstruction}

The complete models above give classes of fourfolds whose entire
numerical middle form can be recovered. The following obstruction
limits their use as smooth-specialization targets. It concerns
the full cohomology ring and is independent of the abelian Hodge
and numerical--homological inputs.

For a smooth projective fourfold $V$, define
\[
 \mu_V:\Sym^2H^2(V,\Q_\ell)\longrightarrow H^4(V,\Q_\ell),
 \qquad a\odot b\longmapsto a\cup b.
\]
Consider the properties
\begin{align*}
 \mathcal P(V)&:\quad H^1(V)=0\ \hbox{and}\ \mu_V\hbox{ is injective},\\
 \mathcal Q(V)&:\quad\text{there exists }0\ne a\in H^2(V)
                    \text{ with }a^2=0.
\end{align*}
They are mutually exclusive. Indeed, a nonzero vector has nonzero
square in its symmetric algebra over the characteristic-zero
coefficient field. This remains true for $\ell=2$ and after
arbitrary coefficient-field extension.

\begin{lemma}\label{bd:smooth-invariance}
In a smooth proper family with $\ell$ invertible on the base,
geometric specialization preserves the graded cohomology ring.
Consequently $\dim H^1$, injectivity of $\mu$, and existence of
a nonzero square-zero degree-two class are unchanged. The same
holds along any finite chain of smooth proper traits on which
$\ell$ is invertible, with either orientation at every step.
\end{lemma}
\begin{proof}
Smooth proper base change supplies the geometric
cospecialization isomorphisms. Functoriality of cup product
identifies their multiplication maps; see
\cite[Theorems 20.2 and 20.4]{MilneEtale}.
Passing to the inverse systems of finite coefficients and
then to $\Q_\ell$ gives graded algebra isomorphisms. They
preserve the three stated properties in both directions.
Composition proves the chain assertion.
\end{proof}

\begin{proposition}\label{bd:power-closure}
Let $i:Y\hookrightarrow V^n$ be a smooth four-dimensional
complete intersection of ample divisors, taken through smooth
successive sections. If $\mathcal P(V)$ holds, then
$\mathcal P(Y)$ holds. If $\mathcal Q(V)$ holds, then
$\mathcal Q(Y)$ holds. Both implications persist through
every finite iteration of the construction.
\end{proposition}
\begin{proof}
Weak Lefschetz gives isomorphisms $H^j(V^n)\to H^j(Y)$ for
$j<4$ and an injection in degree four. These identifications
respect multiplication. If $H^1(V)=0$, put $E=H^2(V)$ and use
K\"unneth to write
\[
 H^2(V^n)=\bigoplus_i E_i,
 \qquad
 \Sym^2\left(\bigoplus_i E_i\right)
 =\bigoplus_i\Sym^2E_i\ \oplus\!\bigoplus_{i<j}E_i\otimes E_j.
\]
The first summands map injectively into distinct factor
$H^4$ summands by $\mathcal P(V)$. The second map
isomorphically to distinct $H^2\otimes H^2$ summands.
Thus $\mu_{V^n}$ and then $\mu_Y$ are injective, and
$H^1(Y)=0$.

For $\mathcal Q$, pull its nonzero witness from one factor.
It remains nonzero because the projection has a section
after basepoints are chosen on the other factors. Its
restriction to $Y$ is still nonzero by the degree-two
Lefschetz isomorphism, and its square remains zero.
Apply the same arguments successively.
\end{proof}

\begin{theorem}\label{bd:separation}
Let $X$ be a smooth four-dimensional complete intersection
in projective space, and let $Y$ be $X$ or any fourfold
obtained from it by finitely many admissible power sections.
There is no smooth proper trait, nor any finite chain of
such traits, joining $Y$ to either of the following:
\begin{enumerate}
\item a product $C\times B$ of a curve and a threefold,
 or any finite admissible power-section iteration from it;
\item a fourfold admitting an abelian envelope as in
 Section~\ref{mo:sec-towers}.
\end{enumerate}
The nonexistence holds before imposing preservation of
polarizations or specified algebraic cycles.
\end{theorem}
\begin{proof}
For a proposed finite chain choose $\ell$ invertible on all
of its traits. The smooth complete intersections of a fixed
multidegree form a connected open parameter space, with a
smooth proper universal family. A smooth successive flag exists
by Bertini. Weak Lefschetz computes the low-degree cohomology
there, and smooth proper base change and the hyperplane class
give $H^1(X)=0$ and $H^2(X)=\Q_\ell h$ on every smooth member.
The square $h^2$ is nonzero since $\int_Xh^4=\deg(X)>0$
is nonzero in $\Q_\ell$. Hence $\mathcal P(X)$ and,
by Proposition~\ref{bd:power-closure}, $\mathcal P(Y)$ hold.

On $C\times B$, the pullback $t$ of a point is
nonzero in $H^2$ and satisfies $t^2=0$, already in Chow.
Every indicated iteration therefore has $\mathcal Q$.
This includes genus zero, for which $H^1$ alone may fail
to distinguish the two families. An abelian envelope in
$A_0^m$ has $H^1$ of dimension $8m>0$. Both alternatives
contradict Lemma~\ref{bd:smooth-invariance}.
\end{proof}

\begin{corollary}\label{bd:no-curve-map}
A fourfold $Y$ as in Theorem~\ref{bd:separation} has no
surjective morphism to a smooth projective curve. In
particular, it has no generically finite dominant morphism
to a product $C\times B$.
\end{corollary}
\begin{proof}
For a surjection $f:Y\to C$, the pullback of a point is
an effective nonzero divisor; its intersection with an
ample cube is positive. Its cohomology class is therefore
nonzero, while its square is zero by pullback. This
contradicts $\mathcal P(Y)$. Compose a proposed map to
$C\times B$ with the curve projection.
\end{proof}

For an explicit starting fourfold in every characteristic,
choose $d\ge7$ prime to $p$ and take
$X_d=\{\sum_{i=0}^5x_i^d=0\}\subset\PP^5$.
Its partial derivatives show smoothness and adjunction gives
$K_{X_d}=(d-6)h$ ample. The obstruction applies to all its
finite admissible power-section iterations. It is a
restriction on this smooth comparison procedure, independent
of the sign of $P_h^2(X_d)$. It also leaves open finite maps
in the opposite direction, which are the ones relevant to
descent of positivity.

\subsection{Rigidity with a fixed geometric generic fibre}
\label{bd:fixed-generic}

The ring obstruction above requires no marking or fixed polarization.
When a constant comparison model exists, the polarized situation
has a stronger rigidity consequence of Matsusaka--Mumford
\cite[Theorem~2 and Corollary~1]{MatsusakaMumford1964}. Here
birationally ruled means birational to a product with \(\PP^1\);
it does not mean merely dominated by a family of rational curves.

\begin{lemma}\label{bd:numerical-twist}
Let \(\mathcal W/R\) be smooth and projective with geometrically
integral fibres over a discrete valuation ring. A numerically trivial
line bundle on its geometric generic fibre, if defined over the
fraction field, extends to a line bundle on \(\mathcal W\) whose
geometric special restriction is numerically trivial. Twisting a
relatively ample line bundle by this extension preserves relative
ampleness.
\end{lemma}
\begin{proof}
The total space is regular. The closure of a Cartier divisor
representing the generic line bundle is therefore a Cartier divisor.
On a geometric fibre, numerical triviality of a divisor is equivalent
to algebraic triviality of a positive multiple
\cite[Theorem~6.3(a),(b)]{KleimanPicard}.
Its rational \(\ell\)-adic first Chern class vanishes. Smooth proper
base change carries this class to zero on the geometric special fibre,
so all its numerical divisor tests vanish there. Ampleness is
unchanged under numerical equivalence. The twisted line bundle
is ample on the closed fibre and hence relatively ample on the trait.
\end{proof}

\begin{theorem}\label{bd:fixed-rigidity}
Let \(k\) be an algebraically closed field of characteristic \(p\),
let \((V,h)\) be a smooth projective polarized geometrically integral
variety over \(k\), and let \(R\) be an excellent
discrete valuation \(k\)-algebra with fraction field \(K\).
Suppose \((\mathcal V,\mathcal L)/R\) is a smooth projective
family with geometrically integral fibres and relative ample
line bundle, and that a geometric generic isomorphism
\(V_{\bar K}\simeq\mathcal V_{\bar K}\) identifies the numerical
polarizations. If either geometric special fibre of the comparison
is not birationally ruled, then after a finite, possibly inseparable,
extension of \(K\) and normalization and localization at a branch,
the specified isomorphism extends to an actual isomorphism
with the constant family. It preserves the numerical special
polarization.

If \((V,h)\) is defined over a finite field, the same conclusion
holds on an arbitrary excellent equal-characteristic-\(p\)
trait, after the chosen embedding of its field of definition
in the geometric generic field; no \(k\)-algebra structure on
the original trait is needed. In dimension four, the marked
constant family's primitive numerical form and negative index
are unchanged.
\end{theorem}
\begin{proof}
Descend the geometric generic isomorphism and its inverse
to a finite fraction-field extension \(K'/K\). Normalize \(R\)
in \(K'\) and localize at a chosen extension of the valuation.
Excellence gives a finite normalization; the localization is
a discrete valuation ring \(R'\). Both smooth families are
defined over \(R'\). After taking a common integral multiple of
the polarizations, transport the line bundle of the constant
family to the generic fibre of the other family. Its quotient
by the given relatively ample line bundle is numerically trivial.
Lemma~\ref{bd:numerical-twist} extends this quotient and gives
a relatively ample twist with exactly matching generic line
bundles and unchanged special numerical class. Apply
Matsusaka--Mumford to the two polarized families. The generic
isomorphism extends uniquely and its special graph is the graph
of the special isomorphism.

In the finite-field case, enlarge \(K'\) to contain the given
finite field \(\F_q\). Its elements and the inverses of its
nonzero elements are integral over \(R\), using \(T^q-T=0\).
Thus \(\F_q\) is contained in \(R'\) and its residue field.
The constant comparison family over \(\F_q\) is defined and
the preceding argument applies. Algebraically closed base
extension preserves numerical groups, their products and
intersection degrees by Lemma~\ref{tr:numerical-basechange}.
Consequently the actual special isomorphism preserves the
specified primitive form and its negative index.
A marked cycle from the constant variety has its constant closure
and specialization under this actual model isomorphism.
Intersection with a constant numerical dual basis also shows that
any numerically zero geometric generic cycle specializes to numerical
zero; no new numerical ambiguity occurs in this comparison.
\end{proof}

\begin{corollary}\label{bd:ample-rigidity}
For every smooth projective fourfold \(X\) and fixed \(n\ge2\),
every sufficiently large admissible power section \(Y\subset X^n\)
has ample canonical bundle and is not birationally ruled.
Theorem~\ref{bd:fixed-rigidity} therefore applies to its fixed
geometric generic comparison under the stated base hypotheses.
\end{corollary}
\begin{proof}
With the notation of Section~\ref{mo:sec-selector}, adjunction gives
\[
 K_Y=(K_{X^n}+dbH)|_Y
     =\left(\sum_i p_i^*(K_X+db h)\right)\big|_Y .
\]
For sufficiently large \(b\), each \(K_X+db h\) is ample.
A nonzero pluricanonical section is incompatible with birational
ruledness: on a birational model \(\PP^1\times T\), take the
smooth locus of \(T\). The birational map to the given proper
smooth variety is defined away from codimension at least two.
The pulled-back section extends across that locus by regularity
and restricts to a section of \(\mathcal O_{\PP^1}(-2m)\) on
the fibres for some \(m>0\), which is zero. This contradicts
nonzero pullback along a birational map. An ample canonical
bundle has a positive power with a nonzero section.
\end{proof}

This argument does not apply to a genuinely varying arithmetic
spread lacking the constant comparison model. It also does not
exclude every positive special fibre or every singular degeneration.

\subsection{Retention under products and a four-dimensional cut}

A higher-dimensional positive factor cannot remove an existing
negative primitive packet on the first factor in the following
product-and-cut construction.

\begin{proposition}\label{bd:product-retention}
Let \(X\) be a smooth projective fourfold with ample rational
class \(a\) and \(W\) a smooth projective \(r\)-fold with ample
rational class \(h\), where \(r\ge1\). Put
\(H=p_X^*a+p_W^*h\).
For \(z,w\in P_a^2(X)\), the actual pullbacks are primitive
numerical codimension-two classes on \(X\times W\), and
\begin{equation}\label{eq:bd-product-scale}
 \deg_{X\times W}\bigl(p_X^*z\,p_X^*w\,H^r\bigr)
 =\deg_W(h^r)Q_X(z,w).
\end{equation}
If \(i:Z\hookrightarrow X\times W\) is a smooth four-dimensional
ample complete intersection with \([Z]=cH^r\) for \(c>0\),
and restriction of numerical divisors is surjective, then
\(z\mapsto i^*p_X^*z\) embeds \(P_a^2(X)\) in
\(P^2_{H|_Z}(Z)\), with
\begin{equation}\label{eq:bd-cut-scale}
 Q_Z(i^*p_X^*z,i^*p_X^*w)
 =c\deg_W(h^r)Q_X(z,w),\qquad \nu(Z)\ge\nu(X).
\end{equation}
\end{proposition}
\begin{proof}
Represent numerical classes by actual rational cycles.
In the expansion of \(H^{r+1}p_X^*z\), the term with no \(a\)
vanishes by dimension; every other term contains \(az=0\)
numerically. Pullback preserves numerical zero by the projection
formula. This gives numerical primitivity on the product.
In its pairing the class \(zw\) already has top codimension on
\(X\); the only surviving term of the expansion of \(H^r\) is \(h^r\),
which proves \eqref{eq:bd-product-scale}. Restriction and the
fundamental cycle of \(Z\) give the pairing in
\eqref{eq:bd-cut-scale}.

For all divisor tests on \(Z\), lift a divisor to the product.
Subtract its two factor restrictions; the remaining divisor
has cohomological bidegree \((1,1)\) by the usual Picard--Albanese
decomposition. In the pairing with \(i^*p_X^*z\) and \(H|_Z\),
a divisor from \(X\) contributes only a multiple of
\(\deg_X(zaD_X)=0\); one from \(W\) contributes only a multiple
of \(\deg_X(za^2)=0\). For a mixed divisor, the degree on \(X\)
is odd and cannot equal the top degree eight. All intersection
tests therefore vanish. This calculation uses cycle classes of
actual cycles to compute degrees, not a numerical-to-homological
comparison. Since \(Q_X\) is nondegenerate on \(P_a^2(X)\) and
the scaling factor is positive, the embedding is injective and
preserves the negative index of every negative-definite packet.
\end{proof}